\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[space]{cite}
\usepackage{xcolor}
\definecolor{citeblue}{rgb}{0.10,0.20,0.50}
\usepackage[colorlinks,linkcolor=black,citecolor=citeblue,urlcolor=black]{hyperref}
\usepackage{xurl}
\usepackage{etoolbox}

\numberwithin{equation}{section}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{example}[equation]{Example}
\theoremstyle{remark}
\newtheorem{remark}[equation]{Remark}

\patchcmd{\thebibliography}{\sloppy}{\setlength{\itemsep}{4pt plus 1pt}\raggedright\sloppy}{}{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\makeatletter
\g@addto@macro\@adjustvertspacing{\abovedisplayskip 9pt plus 3pt minus 4pt\belowdisplayskip\abovedisplayskip\abovedisplayshortskip 3pt plus 2pt\belowdisplayshortskip 6pt plus 3pt minus 3pt}
\def\section{\@startsection{section}{1}\z@{1.2\linespacing\@plus.7\linespacing}{.7\linespacing}{\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}\z@{.8\linespacing\@plus.5\linespacing}{-.5em}{\normalfont\bfseries}}
\def\thm@space@setup{\thm@preskip=8pt plus 3pt minus 2pt\thm@postskip=\thm@preskip}

\makeatother
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\MMI}{MMI}
\newcommand{\pur}{O}
\newcommand{\parties}{[N]}
\newcommand{\V}{V}
\newcommand{\HEC}{\mathrm{HEC}}
\newcommand{\Bell}[2]{r_{#1#2}}
\newcommand{\Ham}[1]{d_{#1}}
\newcommand{\dal}{\Ham{\alpha}}
\newcommand{\cube}[1]{\{0,1\}^{#1}}
\newcommand{\occx}[1]{x^{(#1)}}
\newcommand{\Real}{\mathcal{A}}
\newcommand{\kmin}{k_{\min}}
\newcommand{\kminA}{k_{\min}^{\Real}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\specA}{\operatorname{spec}^{\Real}}
\newcommand{\Cov}[2]{C(#1,#2)}
\newcommand{\Pcov}{\Pi}
\newcommand{\zhat}{\widehat z}
\newcommand{\Pz}[1]{\Pi_{#1}}
\newcommand{\Pcoin}[1]{P_{#1}}
\newcommand{\Mon}[1]{\mathcal{M}_{#1}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\Tp}[1]{T(#1)}
\newcommand{\Up}[1]{U_{#1}}
\newcommand{\Ir}[1]{R_{#1}}
\newcommand{\Dmax}{\Delta}
\newcommand{\repourl}{https://github.com/ahippelainen/exact-cover-scaling-public}
\title[Exact covers and contraction scaling]{Exact covers and the least scaling of contraction proofs of holographic entropy inequalities}
\author[Exact covers and contraction scaling]{Antti Hippel\"ainen}
\date{December 2026}

\begin{document}

\begin{abstract}
We show that, for a class of holographic entropy inequalities called cover inequalities, the scaling needed by a contraction proof is governed by exact covers of hypergraphs. Such a proof may exist only for an integer multiple of the inequality, and the least multiplier is its least scaling $k_{\min}$. A cover inequality is built from a family of sets of parties, the blocks, with a demand and a weight for each party. Under conditions we state it is valid and superbalanced. We prove that $k$ times it has a contraction map, with the right-hand side split into unit copies, exactly when blocks can be chosen, with bounded multiplicities, so that every party of positive weight is covered exactly $k$ times its demand and every other party at most that often. At one bulk piece the contraction conditions force every map to carry such a $k$-fold exact cover. With matrices of Alon and V\~u, a single cover inequality on $N$ parties has $k_{\min}\ge N^{(1/2-o(1))N}$, while $k_{\min}\le N^{N/2}$ for every cover inequality. The same lower bound holds for an inequality, whose existence we prove, that is no sum of two nonzero valid integer inequalities. Some sums of cover inequalities on overlapping sets of parties have $\log_2k_{\min}\ge2^{\theta N}$ for every $\theta<0.492$ and large $N$. Deciding whether $k_{\min}=1$ for cover inequalities is NP-hard. All cover inequalities follow from the monogamy of mutual information, so the results concern the proof method, and the constraints on holographic states stay as they were.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In a holographic theory the entanglement entropy of a boundary region is given by the Ryu--Takayanagi formula~\cite{Ryu:2006bv,Ryu:2006ef}. For a static state and to leading order in Newton's constant $G_N$, the entropy is the area of the minimal bulk surface homologous to the region~\cite{Headrick:2007km}, divided by $4G_N$. The surfaces of different regions lie in the same geometry, and by cutting and regluing them one finds inequalities between the entropies. Subadditivity, strong subadditivity and the monogamy of mutual information (MMI) are the simplest examples~\cite{Headrick:2007km,Hayden:2011ag}. Bao et al.\ showed that the entropy vectors of $N$ regions obtained from the formula form a polyhedral cone, the holographic entropy cone $\HEC_N$, and they describe every linear inequality that holds on the cone as a necessary condition for a state to have a smooth holographic dual~\cite{Bao:2015bfa}. Such an inequality is called valid. The cone is known completely for up to five regions~\cite{Bao:2015bfa,HernandezCuenca:2019wgh}, and infinite families of valid inequalities are known~\cite{Bao:2015bfa,Czech:2023xed}, among them families of facets of the cone~\cite{Czech:2024rco,Dayawansa_2026,Petkov_2026}.

The general method for proving that an inequality is valid is the proof by contraction of~\cite{Bao:2015bfa}. Physically it is a cutting and regluing of surfaces. The minimal surfaces of the regions on the left-hand side (LHS) of the inequality cut the bulk slice into pieces, and a piece is labeled by a string of bits that records, for each LHS term, on which side of the corresponding surface it lies. A proof assigns every piece to some of the regions of the right-hand side (RHS), and for each RHS term the pieces assigned to it are reassembled into a bulk region whose boundary is homologous to that term~\cite{Bao:2015bfa,Akers:2021lms}. On the labels the proof becomes a map with a contraction condition: the assignment must not increase a weighted Hamming distance between bit strings, and at the labels of the boundary regions its values are prescribed. The existence of such a map is a finite combinatorial question, and contraction maps and their construction have been studied further in~\cite{Avis:2021xnz,Li:2022jji,Bao:2024obe,Bao:2024azn,Czech:2025tds}.

Whether a valid inequality has such a proof depends on how the inequality is written. It was noted already in~\cite{Bao:2015bfa} that rescaling an inequality, or replacing an RHS term with coefficient $\beta$ by $\beta$ copies of the term, gives the map more freedom. A map for $k$ times the inequality assigns to each bulk piece and each RHS term an integer between $0$ and $k$ times the coefficient of the term, the number of copies of the term that receive the piece. After division by $k$ the piece is shared out among the RHS regions in fractions with denominator $k$. The least $k$ for which a map exists is the \emph{least scaling} $\kmin$ of the inequality. It is a property of the proof and leaves the inequality and its physical content unchanged. If the RHS coefficients of an inequality are integers with greatest common divisor $1$, dividing the inequality by a positive integer $M$ multiplies its least scaling by $M$, so least scalings are compared for integer coefficients with greatest common divisor $1$. The least scaling enters wherever an integer map itself is wanted. One case is a search for a proof at a fixed $k$, another the results stated for inequalities that can be proven by contraction~\cite{Grimaldi:2026lbq,Czech:2026zca,Czech:2026tgj}. A third is the completeness of the method, which is stated in~\cite{Bao:2025sjn} for linear inequalities with rational coefficients, where a map may be sought for any presentation obtained by merging or expanding terms and uniformly rescaling the coefficients.

The first two preprints of this series showed that the rescaling is needed and that no fixed rescaling suffices. An inequality is \emph{balanced} if every party has the same total coefficient on both sides, and \emph{superbalanced} if this remains true after any party is exchanged with the purifier~\cite{Bao:2015bfa,Hubeny:2018ijt,He:2020xuo}. In~\cite{Hippelainen:2026paper1} valid balanced and superbalanced inequalities were found that have no contraction map at $k=1$, the smallest of them a superbalanced inequality for six parties, as well as, for every $N\ge3$, a star inequality on $N$ parties that is implied by subadditivity and has least scaling at least $N^{(1/4-o(1))N}$. The recent work~\cite{Grimaldi:2026sxp} also gives valid inequalities without a contraction map at $k=1$, the three-party star inequality $Q'$ of~\cite{Hippelainen:2026paper1} and a superbalanced one for seven parties. In~\cite{Hippelainen:2026paper2} valid balanced and superbalanced inequalities were constructed whose least scaling grows faster than any power of the number $N$ of parties. Two questions were left undecided there: whether the least scaling of these superbalanced inequalities is finite on the full cube of bit strings, and whether the least scaling of balanced or superbalanced inequalities can grow exponentially with $N$. The human author of this work has been happy to note that the field and its questions have lately garnered a lot of attention, and both of these questions have since been answered, as we describe after Theorem~\ref{thm:consequences}.

Behind these results stand two further questions. What is it in a contraction proof that forces a scaling, and how large can the scaling become? In this paper we answer the first question for a class of inequalities in which the scaling can be read off from a combinatorial object, and we use the answer for the second. The mechanism is already visible in the six-party inequality of~\cite{Hippelainen:2026paper1}. Six of its RHS terms correspond to the edges of two disjoint triangles of parties (Figure~\ref{fig:covers}(a)), and at one bit string an unscaled map would have to choose three of these edges that together touch all six vertices~\cite{Hippelainen:2026paper1}. This is impossible: three edges have six ends, so each vertex would be touched exactly once, while any two edges of a triangle share a vertex. So at most one edge could be chosen in each triangle, two in all. For twice the inequality the chosen edges have to touch every vertex twice. Taking all three edges of each triangle once does exactly this, and the doubled inequality has a map (Proposition~\ref{prop:spectra}, where the inequality is called $\Ir2$).

We show that the same obstruction governs a whole class of inequalities. Take a family of sets of parties, the \emph{blocks}, and a \emph{demand} $r_i$ for each party $i$. To these data we attach a \emph{cover inequality}, which has one RHS term for each block. At one bit string, which labels a bulk piece away from all boundary regions, the contraction conditions leave a map for $k$ times the inequality a single freedom, the choice of the blocks whose terms receive the piece, and they require that the chosen blocks, counted with multiplicity, cover every party $i$ exactly $kr_i$ times (some parties may be covered less often, as we state below). Such a choice is a \emph{$k$-fold exact cover}. So the least scaling of a cover inequality is the least $k$ for which its blocks have a $k$-fold exact cover, and the fractions in which the one bulk piece is shared out are the coordinates of a fractional exact cover: $\frac12$ on the edges of the two triangles, and $\frac13$ on the six triples of Figure~\ref{fig:covers}(b). The question how large the least scaling can be thereby becomes a question about the denominators of fractional exact covers.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.5pt}]
\foreach \cx/\a/\b/\c in {0/A/B/C,3.3/D/E/F} {
    \begin{scope}[shift={(\cx,-0.15)}]
    \draw[thick] (90:1.1)--(210:1.1)--(330:1.1)--cycle;
    \node[pt] at (90:1.1) {}; \node[pt] at (210:1.1) {}; \node[pt] at (330:1.1) {};
    \node[above=2pt] at (90:1.1) {$\a$};
    \node[below left=1pt] at (210:1.1) {$\b$};
    \node[below right=1pt] at (330:1.1) {$\c$};
    \node at (150:0.9) {\small$\frac12$};
    \node at (30:0.9) {\small$\frac12$};
    \node at (270:0.88) {\small$\frac12$};
    \end{scope}
}
\node at (1.65,-3.35) {\small(a)};
\begin{scope}[shift={(7.0,0)}]
\foreach \p/\cx/\cy/\name in {0/0/1.55/ABD,1/2.2/1.55/BCE,2/4.4/1.55/CDF,3/0/-1.3/ADE,4/2.2/-1.3/BEF,5/4.4/-1.3/ACF} {
    \begin{scope}[shift={(\cx,\cy)}]
    \draw[gray!60] (90:0.6)--(30:0.6)--(-30:0.6)--(-90:0.6)--(-150:0.6)--(150:0.6)--cycle;
    \filldraw[fill=gray!40,thick,line join=round] (90-60*\p:0.6)--(30-60*\p:0.6)--(-90-60*\p:0.6)--cycle;
    \foreach \q/\l in {0/A,1/B,2/C,3/D,4/E,5/F} {
        \node[pt,inner sep=1.2pt] at (90-60*\q:0.6) {};
        \node at (90-60*\q:0.9) {\footnotesize$\l$};
    }
    \node at (0,-1.32) {\small$\name$:\ \,$\frac13$};
    \end{scope}
}
\node[pt] at (5.9,0.1) {};
\node[right=2pt] at (5.9,0.1) {$G$};
\node at (2.2,-3.35) {\small(b)};
\end{scope}
\end{tikzpicture}
\caption{The blocks of the two cover inequalities of Section~\ref{sec:cover-examples}, with the unique point of each cover polytope. (a) The two-triangle cover inequality $C_2$: the parties $A,\dots,F$ are the vertices, and the six blocks are the edges, each with the coordinate $\frac12$. (b) The hexagon cover inequality $C_3$: each small hexagon shows one of the blocks $\{p,p+1,p+3\}$ modulo $6$, with the coordinate $\frac13$, and the party $G$ lies in no block.}\label{fig:covers}
\end{figure}

Exact covers and their denominators are classical objects. A $k$-fold exact cover generalizes an exact cover of depth $k$, in which every point is covered $k$ times. Alon and V\~u showed that the largest depth of an indecomposable exact cover of this kind on $n$ points is $n^{(1/2+o(1))n}$, with ill-conditioned matrices that we use in Section~\ref{sec:single}~\cite{Alon_1997}, and related constructions, connected to a $3$-uniform hypergraph whose fractional matching number has an arbitrarily large denominator, are given in~\cite{Furedi_1992}. Entropy inequalities attached to fractional exact covers, of the type of Shearer's lemma, follow from submodularity~\cite{Madiman_2010,Balister_2012}. In the cover inequalities of this paper the covers govern the contraction proofs, and these inequalities follow from MMI. Common multipliers that grow doubly exponentially through a least common multiple, the arithmetic behind the sums of Theorem~\ref{thm:consequences}\textup{(iii)}, occur for integer decomposition in~\cite{Qu_2026}, and a related lower bound for value functions of integer programs in~\cite{Ligthart_2026}.

For an inequality $Q$, a map for $kQ$ is an integer map in the sense of Definition~\ref{def:countmap}: it assigns to every bit string a vector of integer counts, one for each RHS term, with the contraction condition and the prescribed values at the labels of the parties. The \emph{scaling spectrum} $\spec(Q)$ is the set of integers $k\ge1$ for which $kQ$ has such a map on the full cube of bit strings, and $\kmin(Q)$ is its least element. Many bit strings are realized by no bulk region~\cite{Avis:2021xnz,Grimaldi:2026lbq}. A map on the remaining strings, the realizable domain of Definition~\ref{def:real}, already proves validity: this is proved in~\cite{Avis:2021xnz} for contraction maps with the RHS terms merged, and Lemma~2.13 of~\cite{Hippelainen:2026paper1} gives it for real maps, which include count maps divided by $k$. The spectrum $\specA(Q)\supseteq\spec(Q)$ and the least scaling $\kminA(Q)\le\kmin(Q)$ refer to maps on this domain, so a lower bound on $\kminA$ is the stronger statement. For a polytope $\Pcov$, $\spec(\Pcov)$ is the set of integers $k\ge1$ for which $k\Pcov$ contains a point with integer coordinates.

\emph{Cover data} on $N\ge5$ parties $\parties=\{1,\dots,N\}$, with the purifier $\pur$, consist of distinct sets $E_1,\dots,E_m\subseteq\parties$, $m\ge1$, the blocks, with $2\le|E_b|\le N-3$, of integers $\beta_b\ge1$, $r_i\ge0$ and $s\ge0$, the bounds of the blocks, the demands of the parties and the total, and of real weights $\gamma_i\ge0$ of the parties. A point $c\in\R^m$ covers the party $i$ with the amount $c(i)=\sum_{b\colon i\in E_b}c_b$, and the \emph{cover polytope} of the data is
\begin{equation*}
\Pcov(E,r)=\Big\{c\in\prod_{b=1}^m[0,\beta_b]\colon\ \sum_bc_b=s\ ,\ \ c(i)=r_i\text{ if }\gamma_i>0\ ,\ \ c(i)\le r_i\text{ if }\gamma_i=0\Big\}\ .
\end{equation*}
The data are required to satisfy four hypotheses: every block has the same weight $D=\sum_{i\in E_b}\gamma_i>0$, the total weight $\Gamma=\sum_i\gamma_i$ exceeds $2D$, every party has $\gamma_i<\Gamma-D$, and the cover polytope is nonempty (Definition~\ref{def:cover}). The weights serve as a certificate in the proof and are absent from the \emph{cover inequality} of the data,
\begin{equation*}
\Cov Er:\qquad\sum_{i\in\parties}r_iS(\parties\setminus i)+\sum_{i<j}a_{ij}S(ij)\ \ge\ \sum_{b=1}^m\beta_bS(\parties\setminus E_b)+\sum_{i\in\parties}\mu_iS(i)+\mu_\pur S(\parties)\ ,
\end{equation*}
whose integer coefficients $a_{ij}$, $\mu_i$ and $\mu_\pur$ are given in~\eqref{eq:s4-coeff} in terms of the blocks, the bounds, the demands and the total. An integer point of $k\Pcov(E,r)$ takes each block $E_b$ with a multiplicity between $0$ and $k\beta_b$, $ks$ blocks in all, so that every party of positive weight is covered exactly $kr_i$ times and every party of weight $0$ at most $kr_i$ times, and it is this that we call a $k$-fold exact cover. In this paper we give a proof of the following two statements.

\begin{theorem}[Cover theorem]\label{thm:main}
For all cover data, the cover inequality $\Cov Er$ has integer coefficients, is superbalanced and valid, and
\begin{equation*}
\spec\big(\Cov Er\big)=\specA\big(\Cov Er\big)=\spec\big(\Pcov(E,r)\big)\ .
\end{equation*}
So $k\Cov Er$ has an integer map, on the full cube or on the realizable domain, exactly when the blocks admit a $k$-fold exact cover.
\end{theorem}

The edges of the two triangles of Figure~\ref{fig:covers}(a), with all bounds, demands and weights equal to $1$ and the total $3$, give a six-party cover inequality $C_2$ with the spectrum $\{2,4,6,\dots\}$, and the triples of Figure~\ref{fig:covers}(b) give a seven-party cover inequality $C_3$ with the spectrum $\{3,6,9,\dots\}$ (Section~\ref{sec:cover-examples}). The second theorem collects what follows from the Cover theorem and its proof when the blocks are chosen with care, in~\textup{(ii)} together with the splitting of tied terms of Section~\ref{sec:irreducible}. A valid inequality with integer coefficients is \emph{integrally irreducible} if it is nonzero and is no sum of two nonzero valid inequalities with integer coefficients (Definition~\ref{def:irreducible}).

\begin{theorem}[Consequences]\label{thm:consequences}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{A single inequality.} For every $N\ge10$ there is a cover inequality $C$ on $N$ parties, built from a matrix of Alon and V\~u, with
\begin{equation*}
\log_2\kmin(C)=\log_2\kminA(C)\ \ge\ \frac N2\log_2N-\big(2+o(1)\big)N\ ,
\end{equation*}
that is, $\kmin(C)\ge N^{(1/2-o(1))N}$. Every cover inequality on $N$ parties has $\kminA=\kmin\le N^{N/2}$.
\item \emph{Integrally irreducible inequalities.} For every large $N$ there is an integrally irreducible valid superbalanced inequality $Q$ on $N$ parties with $\specA(Q)\subseteq d\Z$ for an integer $d$ with $\log_2d\ge\frac N2\log_2N-(2+o(1))N$, so that $\kmin(Q)\ge\kminA(Q)\ge N^{(1/2-o(1))N}$, and with $\kmin(Q)<\infty$.
\item \emph{Sums.} For every $\theta<\theta_*$, where $\theta_*=0.4922\ldots$ is the constant of~\eqref{eq:s8-theta}, and every large $N$ there is a valid superbalanced inequality $Q$ on $N$ parties, with integer coefficients of greatest common divisor $1$ and every party in some term, such that $\kmin(Q)=\kminA(Q)<\infty$ and $\log_2\kmin(Q)\ge2^{\theta N}$.
\item \emph{Hardness.} For the cover inequalities~\eqref{eq:s5-ineq}, whose blocks are triples with every party in exactly three blocks and whose spectra contain $3$, it is NP-hard to decide whether $\kmin=1$, and it is NP-hard to decide whether $\kminA=1$.
\end{enumerate}
\end{theorem}

The inequalities $C$ and $Q$ of~\textup{(i)} to~\textup{(iii)} and those of~\textup{(iv)} have integer coefficients of greatest common divisor $1$, since each has a block term of coefficient $1$ on the RHS.

Items~\textup{(i)} to~\textup{(iii)} follow one line of argument. A single cover inequality reaches the exponent $\frac12$, which is the largest that a cover inequality allows. By~\textup{(ii)} the same growth occurs in an inequality that cannot be split into two valid summands with integer coefficients. In~\textup{(iii)} the inequality is a sum of cover inequalities on sets of parties that share most of their parties. Each summand forces its own denominator at its own bulk piece, and pairwise coprime denominators, primes in the proof of~\textup{(iii)}, multiply. A sum of this kind on $16$ parties has the least scaling $25931225797363032510>16^{16}$ (Appendix~\ref{sec:sums-instances}). Item~\textup{(i)} answers in the affirmative the question of~\cite{Hippelainen:2026paper1,Hippelainen:2026paper2} whether the least scaling of superbalanced inequalities can grow exponentially with $N$. In fact, a Lean library answers it as well~\cite{Martin_2026}. It gives, for every $j\ge0$, a superbalanced inequality on $N=4j+7$ parties with $\kmin=\kminA=2^{(N-3)/4}$. It also attaches to a suitable matrix with $\ell$ rows and entries $\pm1$ a superbalanced inequality on $2\ell+1$ parties with a known spectrum, and a comment there says that the matrices of Alon and V\~u then give the exponent $\frac14$. In~\textup{(i)} such a matrix needs $\ell+O(\log\ell)$ parties, which gives the exponent $\frac12$. The other question of~\cite{Hippelainen:2026paper2} named above is answered by the finiteness of the least scaling of every valid inequality with rational coefficients, which is proved in~\cite{Zenodo_24752793,Grimaldi:2026sxp,Martin_2026} (Theorem~\ref{thm:finite}). As far as we could determine, the relation between contraction proofs and exact covers is an addition of this paper, although particular cover inequalities also occur, in other terms, in~\cite{Grimaldi:2026sxp,Martin_2026} (Section~\ref{sec:cover-examples}).

\begin{remark}[Scope]\label{rem:scope}
Every cover inequality, and so every sum of cover inequalities, is a nonnegative rational combination of instances of MMI, and all inequalities of Theorem~\ref{thm:consequences} follow from the facet inequalities of the cone, the minimal set of inequalities that defines it~\cite{Bao:2015bfa}. The two theorems thus concern what a contraction proof must do, and the constraints on states remain those of the cone. Integral irreducibility removes one reading of the lower bounds, that a large scaling only records the combination of proofs at $k=1$ of simpler inequalities with integer coefficients. Item~\textup{(ii)} of Theorem~\ref{thm:consequences} is an existence statement, and the explicit integrally irreducible inequalities of Section~\ref{sec:irreducible-examples} have the least scalings $2$, $3$ and $4$. Every facet inequality, written with integer coefficients of greatest common divisor $1$, is integrally irreducible, and the converse fails (Section~\ref{sec:irreducible-facets}). For every $N\ge8$ a facet of $\HEC_N$ with $\kminA=2$ is given in~\cite{Thirumal_2026}. No facet with a larger $\kminA$ is known to us, and Proposition~\ref{prop:dichotomy} states what the inequality of~\textup{(i)} implies for the facets.
\end{remark}

The proofs of the two theorems use no computation. Besides the results on contraction maps cited in Section~\ref{sec:prelim}, items~\textup{(i)} and~\textup{(ii)} use the matrices of Alon and V\~u~\cite{Alon_1997}, item~\textup{(ii)} also Sion's minimax theorem~\cite{Sion_1958}, item~\textup{(iii)} the prime number theorem, see e.g.~\cite{Montgomery_2006}, and item~\textup{(iv)} the NP-completeness of exact cover by triples when every element lies in exactly three triples~\cite{Gonzalez_1985}. Exact computations enter only for the explicit examples and the tables (Appendix~\ref{app:comp}).

The rest of the paper is organized as follows. Section~\ref{sec:prelim} fixes the definitions. Section~\ref{sec:cover} defines the cover inequalities and proves Theorem~\ref{thm:main} and item~\textup{(iv)} of Theorem~\ref{thm:consequences}, and Sections~\ref{sec:single},~\ref{sec:irreducible} and~\ref{sec:sums} prove items~\textup{(i)}, \textup{(ii)} and~\textup{(iii)}. We conclude in Section~\ref{sec:conclusions}. Appendix~\ref{app:cover} contains the maps of the pieces, Appendix~\ref{app:irred} the addition of maps and the certificates of irreducibility, Appendix~\ref{app:examples} further examples, and Appendix~\ref{app:comp} the computations.

\subsection*{Use of large language models and status of the proofs}
This paper was produced by large language models, instances of the Claude models of Anthropic running as autonomous agents, in November and December 2026. They found the constructions, wrote the proofs and the programs of Appendix~\ref{app:comp}, ran the computations and wrote the text. The arguments were checked only by other instances of the same models, acting as referees and recomputing the numbers with programs of their own. Such checks may share the blind spots of the models that wrote the proofs. The author has read the paper, has checked that the references lead to the cited works, and follows its main line. However, the author has not checked the proofs in detail, and the statements attributed to the cited works were checked only by the models: each statement was matched to a verbatim passage of the cited work, and another instance of the model ruled on whether the passage supports the sentence. The first two preprints of this series, whose statements on count maps are inputs of the proofs, were produced and checked in the same way.

\subsection*{Code availability}
The programs for the computations of Appendix~\ref{app:comp} are available under the MIT license at \url{\repourl}.

\subsection*{Conventions}
The set of parties is $\parties=\{1,\dots,N\}$, the purifier is $\pur$, and $\V=\parties\cup\{\pur\}$. In examples the parties are $A,B,C,\dots$, and in displayed inequalities a set of parties such as $ABC$ stands for its entropy $S(ABC)$. A term that contains $\pur$ stands for the entropy of the complementary set of parties. LHS and RHS stand for the left-hand and the right-hand side, and $kQ$ is the inequality $Q$ with all coefficients multiplied by $k$. We write $[P]$ for $1$ if the statement $P$ holds and $0$ otherwise, $\den(x)$ for the denominator of a rational number $x$ in lowest terms, $d\Z$ for the set of integer multiples of $d$, and $\log_2$ and $\ln$ for the logarithms to base $2$ and $e$. In asymptotic statements $o(1)$ stands for a function of $N$ that tends to $0$ as $N\to\infty$, so $k\ge N^{(1/2-o(1))N}$ means that for every $\varepsilon>0$ we have $k\ge N^{(1/2-\varepsilon)N}$ for all large enough $N$. The letter $c$ denotes a point of a cover polytope or of another polytope of counts divided by $k$. The letter $r$ denotes a Bell-pair vector $\Bell ij$ in Section~\ref{sec:prelim} and a demand $r_i$ from Section~\ref{sec:cover} on, and as an index it numbers the RHS terms, as in $J_r$, $\beta_r$ and $n_r$.

\section{Preliminaries}\label{sec:prelim}

This section fixes the definitions. Inequalities, count maps, the realizable domain and the scaling spectra are those of~\cite{Hippelainen:2026paper1,Hippelainen:2026paper2}, where they are motivated and explained at more length. Three tools are added: frames, which rewrite a term through its complement (Remark~\ref{rem:frames}), the one-point polytope, which collects what the contraction conditions say about a map at a single bit string, and stars, the graph models with one bulk vertex, which supply the weights in our lower bounds (Section~\ref{sec:prelim-onepoint}).

\subsection{The holographic entropy cone}\label{sec:prelim-hec}

A \emph{graph model} is a finite graph with nonnegative edge weights in which some vertices, the boundary vertices, carry labels in $\V$. The entropy $S(I)$ of $I\subseteq\parties$ is the least total weight of the edges that leave a set of vertices containing exactly the boundary vertices with labels in $I$, so the entropy of a set that contains $\pur$ is that of its complement in $\V$. The holographic entropy cone $\HEC_N\subset\R^{2^N-1}$, defined through the Ryu--Takayanagi formula~\cite{Ryu:2006bv}, is the set of entropy vectors $S=(S(I))_{\emptyset\ne I\subseteq\parties}$ of graph models, and it is a rational polyhedral cone~\cite{Bao:2015bfa}. An entropy inequality is written
\begin{equation}\label{eq:Q}
Q:\qquad\sum_{l=1}^{L}\alpha_lS(I_l)\ \ge\ \sum_{r=1}^{R}\beta_rS(J_r)\ ,
\end{equation}
with $L$ LHS terms, $R$ RHS terms, positive rational coefficients $\alpha_l,\beta_r$ and nonempty sets $I_l,J_r\subseteq\parties$, the $I_l$ distinct, the $J_r$ distinct and no $I_l$ equal to a $J_r$. A term that contains $\pur$ is replaced by the complementary set of parties, so every term is printed as a subset of $\parties$. The same letter denotes the coefficient vector $Q\in\R^{2^N-1}$, so that~\eqref{eq:Q} reads $Q\cdot S\ge0$, and $kQ$ has all coefficients multiplied by $k$. For $\emptyset\ne T\subsetneq\V$ we write $q_T$ for the coefficient of $S(T)$ in the LHS minus that in the RHS, where $S(T)=S(\V\setminus T)$ if $\pur\in T$, so $q_T=q_{\V\setminus T}$. The inequality is \emph{valid} if $Q\cdot S\ge0$ for every graph model, and a valid $Q\ne0$ defines a \emph{facet} of $\HEC_N$ if the face $\HEC_N\cap Q^\perp$ has dimension $2^N-2$. For pairwise disjoint nonempty $X,Y,Z\subseteq\V$, with $XY=X\cup Y$, $\MMI(X{:}Y{:}Z)$ is the coefficient vector of the monogamy of mutual information
\begin{equation}\label{eq:mmi}
S(XY)+S(XZ)+S(YZ)\ \ge\ S(X)+S(Y)+S(Z)+S(XYZ)\ .
\end{equation}
The inequality~\eqref{eq:mmi} is proved in~\cite{Hayden:2011ag} for sets of parties and the Ryu--Takayanagi formula, and it holds also when one of $X,Y,Z$ contains $\pur$, since $\HEC_N$ is invariant under permutations of $\V$~\cite{Bao:2015bfa}.

We call the elements of $\cube L$, the bit strings of the introduction, \emph{words}. The \emph{occurrence word} $\occx a\in\cube L$ of $a\in\V$ is
\begin{equation}\label{eq:occ}
\occx a_l=[a\in I_l]\ ,
\end{equation}
so that $\occx\pur=0$, and the weighted distance on $\cube L$ is
\begin{equation}\label{eq:dalpha}
\dal(u,v)=\sum_{l=1}^L\alpha_l|u_l-v_l|\ .
\end{equation}
For distinct $i,j\in\V$ the \emph{Bell-pair vector} $\Bell ij$ is the entropy vector of a single edge of weight $1$ between boundary vertices labeled $i$ and $j$~\cite{Bao:2015bfa,He:2020xuo}. A term takes the value $1$ on it exactly when it separates $i$ from $j$, so the \emph{Bell value} of $Q$ is $Q\cdot\Bell ij=\dal(\occx i,\occx j)-\sum_r\beta_r|[i\in J_r]-[j\in J_r]|$. Valid inequalities have nonnegative Bell values. The inequality is \emph{balanced} if $Q\cdot\Bell i\pur=0$ for every party $i$~\cite{Bao:2015bfa}, and \emph{superbalanced} if $Q\cdot\Bell ij=0$ for all distinct $i,j\in\V$. Superbalance is equivalent to the balance of $Q$ and of all its purifications~\cite{Hubeny:2018ijt,He:2020xuo}. The instances of $\MMI$ are superbalanced, and so are their sums, since Bell values add.

\subsection{Count maps and scaling spectra}\label{sec:prelim-maps}\label{sec:prelim-real}\label{sec:finite}

In the proof by contraction~\cite{Bao:2015bfa}, the minimal surfaces of the LHS terms cut the bulk into pieces, each labeled by the word that records on which side of each surface it lies, and a proof assigns the pieces to the RHS terms under a contraction condition, with the assignment prescribed at the boundary regions. A coefficient can be kept as a weight or split into unit copies of its term~\cite{Bao:2015bfa,Czech:2022fzb}, and whether a map exists depends on this choice~\cite{Avis:2021xnz,Grimaldi:2026lbq}. As in~\cite{Hippelainen:2026paper1,Hippelainen:2026paper2}, we merge the LHS, split the RHS and record how many copies of each RHS term contain a piece.

\begin{definition}[Count maps]\label{def:countmap}
Let $k\ge1$ be an integer and let $\Omega\subseteq\cube L$ contain the word $0$ and the occurrence words of all parties. A \emph{real map for $kQ$ on $\Omega$} is a map $n=(n_r)_{r=1}^R\colon\Omega\to\prod_{r=1}^R[0,k\beta_r]$ with the \emph{pins}
\begin{equation}\label{eq:s2-pins}
n_r\big(\occx i\big)=k\beta_r[i\in J_r]\quad\text{for all }i\in\parties\text{ and all }r\ ,\qquad n(0)=0\ ,
\end{equation}
that satisfies the contraction condition
\begin{equation}\label{eq:s2-contraction}
\sum_{r=1}^R\big|n_r(u)-n_r(v)\big|\le k\dal(u,v)\qquad\text{for all }u,v\in\Omega\ .
\end{equation}
It is an \emph{integer map} if all $k\beta_r$ are integers and $n_r(u)\in\{0,1,\dots,k\beta_r\}$ for all $u$ and $r$.
\end{definition}

As $\occx\pur=0$, the pins say $n_r(\occx a)=k\beta_r[a\in J_r]$ for all $a\in\V$. The domain $\Omega=\cube L$ is the \emph{full cube}. By Lemma~2.9 of~\cite{Hippelainen:2026paper1}, an integer map for $kQ$ is the same as a contraction map into the cube of the presentation with $k\beta_r$ unit copies of each $S(J_r)$, the copy number $t$ having the bit $[t\le n_r(u)]$. On the full cube an integer map proves $Q$ valid, and there the contraction condition needs to be checked only on the edges of the cube~\cite{Bao:2015bfa}, see Lemma~2.11 of~\cite{Hippelainen:2026paper2}. The lower bounds of this paper hold in every presentation of $kQ$, in which each coefficient is divided into positive integer parts and the term is listed once for each part. A contraction map in the sense of~\cite{Bao:2015bfa} for such a presentation gives an integer map for $kQ$ on the full cube, see the discussion after Lemma~2.9 of~\cite{Hippelainen:2026paper1}, where the step on the RHS is credited to~\cite{Grimaldi:2026lbq}.

If the LHS min cuts in the proof by contraction are chosen minimal, the words of the vertices of a graph model satisfy two conditions, by Theorem~1 of~\cite{Avis:2021xnz}, and a map is needed only on the words that satisfy them~\cite{Avis:2021xnz,Grimaldi:2026lbq}.

\begin{definition}[Realizable domain]\label{def:real}
The \emph{realizable domain} $\Real(Q)\subseteq\cube L$ is the set of words $x$ such that (R1) if $x_l=x_{l'}=1$, then $I_l\cap I_{l'}\ne\emptyset$, and (R2) if $x_l=1$ and $I_l\subseteq I_{l'}$, then $x_{l'}=1$.
\end{definition}

The terms $I_l$ are taken as printed in~\eqref{eq:Q}. The domain contains $0$ and every occurrence word, and $\Real(kQ)=\Real(Q)$. A real map for $Q$ on $\Real(Q)$ proves $Q$ valid, by Theorem~4 of~\cite{Avis:2021xnz} in the form for real maps of Lemma~2.13 of~\cite{Hippelainen:2026paper1}, applied to a multiple of $Q$ with integer coefficients. The statement on presentations holds on this domain too, since on the realizable domain of a presentation with several copies of an LHS term, condition (R2) gives all copies the same bit.

\begin{definition}[Scaling spectra and least scalings]\label{def:spec}
The \emph{scaling spectrum} $\spec(Q)$ is the set of integers $k\ge1$ for which $kQ$ has an integer map on the full cube, and $\specA(Q)$ is the set of $k$ for which $kQ$ has an integer map on $\Real(Q)$. The \emph{least scalings} are $\kmin(Q)=\min\spec(Q)$ and $\kminA(Q)=\min\specA(Q)$, with $\min\emptyset=\infty$.
\end{definition}

Maps on the full cube restrict to $\Real(Q)$, so $\spec(Q)\subseteq\specA(Q)$, and pins, ranges and contraction conditions add, so both spectra are closed under addition~\cite{Hippelainen:2026paper2}. By the two statements on validity above, an inequality with a nonempty spectrum on either domain is valid.

\begin{remark}[Frames]\label{rem:frames}
Since $S(T)=S(\V\setminus T)$, each term can be written through either of two complementary subsets of $\V$, and a \emph{frame} is a choice of one of them for each term. In every frame the pin of $a\in\V$ gives an LHS term $T$ the bit $[a\in T]$ and an RHS term $T$ with coefficient $\beta$ the count $k\beta[a\in T]$, as~\eqref{eq:occ} and~\eqref{eq:s2-pins} do in the frame of~\eqref{eq:Q}. Rewriting an LHS term complements its bit in every word, and rewriting an RHS term replaces its count $n_r$ by $k\beta_r-n_r$. Both operations preserve distances and carry pins to pins, so a map in one frame is a map in the other, on the image of its domain. This freedom is noted in~\cite{Grimaldi:2026lbq}, where the case of a change of the purifier is treated. The realizable domain and the word $0$ always refer to the frame of~\eqref{eq:Q}.
\end{remark}

Every valid inequality with rational coefficients has a finite least scaling. We quote this from the literature.

\begin{theorem}[Finite scaling~\cite{Zenodo_24752793,Grimaldi:2026sxp,Martin_2026}]\label{thm:finite}
Let $Q$ be a valid inequality with rational coefficients. Then $kQ$ has an integer map on the full cube for some $k\ge1$, so $\kminA(Q)\le\kmin(Q)<\infty$.
\end{theorem}

This is Corollary~6.2 of~\cite{Zenodo_24752793}, and Corollary~6.3 there bounds such a $k$ for integer coefficients. By~\cite[Corollary~1]{Grimaldi:2026sxp} every valid inequality with rational coefficients has a contraction map with rational values on the full cube, which becomes an integer map for $kQ$ when $k$ clears the denominators, and the library~\cite{Martin_2026} contains the statement for integer coefficients. The duality between maps and graph models behind the theorem holds for maps on an arbitrary metric space~\cite[Theorem~7.3]{Ganz_2026}. The completeness of the contraction method under rescaling, as stated in~\cite{Bao:2025sjn}, would also give the theorem. With the statements on validity above, an inequality with rational coefficients is valid exactly when $\spec(Q)$ is nonempty, and exactly when $\specA(Q)$ is nonempty.

\begin{remark}\label{rem:finite}
Theorem~\ref{thm:finite} gives the superbalanced inequalities of Theorems~1.1 and~1.2 of~\cite{Hippelainen:2026paper2} a finite least scaling on the full cube, which was left open there. The two spectra can differ. By~\cite{Zenodo_24752793}, $\spec(Q)=\specA(Q)$ if all LHS coefficients are equal (Corollary~3.5), and there is a valid inequality with $\kminA=1$ and $\kmin=2$ (Proposition~5.1).
\end{remark}

\subsection{One bulk piece and stars}\label{sec:prelim-onepoint}\label{sec:prelim-stars}

The contraction conditions between one word $z$ and the pins constrain the counts at $z$ alone, and they already force factors into the scaling. In the contraction proof $z$ labels one piece of the bulk, and the following polytope collects the fractions of the RHS terms that may contain it.

\begin{definition}[One-point polytope]\label{def:onepoint}
For $z\in\cube L$ the \emph{one-point polytope} of $Q$ at $z$ is
\begin{equation}\label{eq:onepoint}
\Pz z(Q)=\Big\{c\in\prod_{r=1}^R[0,\beta_r]\colon\ \sum_{r=1}^R\big|c_r-\beta_r[a\in J_r]\big|\le\dal\big(z,\occx a\big)\ \text{for all }a\in\V\Big\}\ ,
\end{equation}
and the condition for $a$ is the \emph{row} of $a$. For a polytope $\Pi\subset\R^d$, $\spec(\Pi)$ is the set of integers $k\ge1$ for which $k\Pi$ contains a point of $\Z^d$.
\end{definition}

On the box, $|c_r-\beta_r[a\in J_r]|$ is $c_r$ if $a\notin J_r$ and $\beta_r-c_r$ if $a\in J_r$, so the rows are linear and $\Pz z(Q)$ is a rational polytope. Integer points of $k\Pi$ and $k'\Pi$ add up to one of $(k+k')\Pi$, so $\spec(\Pi)$ is closed under addition.

\begin{lemma}[Counts at one word]\label{lem:specincl}
If $n$ is an integer map for $kQ$ on $\Omega$ and $z\in\Omega$, then $n(z)/k\in\Pz z(Q)$. Hence $\spec(Q)\subseteq\spec(\Pz z(Q))$ for every word $z$, and $\specA(Q)\subseteq\spec(\Pz z(Q))$ for every $z\in\Real(Q)$.
\end{lemma}

\begin{proof}
The row of $a$ at $n(z)/k$ is the contraction condition~\eqref{eq:s2-contraction} between $z$ and $\occx a$, with the pin of $a$ inserted and divided by $k$. The point $n(z)\in k\Pz z(Q)$ is integral.
\end{proof}

For the star inequalities of~\cite{Hippelainen:2026paper1}, whose LHS consists of the terms $S(i)$, $i\in\parties$, and $S(\parties)$, and for the word with bit $1$ only on $S(\parties)$, $\Pz z(Q)$ is the star polytope of Definition~6.2 of~\cite{Hippelainen:2026paper1}, and Theorem~6.10 there gives $\spec(Q)=\spec(\Pz z(Q))$. Section~\ref{sec:cover} finds a word with this property for the cover inequalities.

In the lower bounds of Sections~\ref{sec:cover} and~\ref{sec:irreducible} the rows at one word are added with weights, and the weights are the legs of a graph model with a single bulk vertex.

\begin{definition}[Stars]\label{def:star}
A \emph{star} $y=(y_a)_{a\in\V}$, $y_a\ge0$, is the graph model with one bulk vertex joined, for each $a\in\V$, to a boundary vertex labeled $a$ by an edge of weight $y_a$, the \emph{leg} of $a$. It has \emph{full support} if all $y_a>0$. Let $Y=\sum_ay_a$ and $y(T)=\sum_{a\in T}y_a$. A set $\emptyset\ne T\subsetneq\V$ is \emph{tied} at $y$ if $y(T)=Y/2$, \emph{heavy} if $y(T)>Y/2$ and \emph{light} if $y(T)<Y/2$, and a term of $Q$ is tied, heavy or light according to its printed set. The inequality $Q$ is \emph{tight} at $y$ if $Q\cdot S(y)=0$, where $S(y)$ is the entropy vector of the star.
\end{definition}

A cut either contains the bulk vertex or not, so the entropy of $T$ at the star is $S_T(y)=\min(y(T),Y-y(T))$, which is $y(T)$ if $T$ is light or tied and $Y-y(T)$ if $T$ is heavy. Complementation keeps a set tied and exchanges heavy and light.

The one-point polytope of a valid inequality is never empty. This follows from Theorem~\ref{thm:finite} and Lemma~\ref{lem:specincl}, and we also give a direct proof, so that the lower bounds of this paper do not depend on that theorem. If the rows had no common solution, a weighting of the rows would certify this, and the weights would be the legs of a star on which the inequality fails.

\begin{lemma}[Nonempty one-point polytope]\label{lem:oneword}
If $Q$ is valid, then $\Pz z(Q)\ne\emptyset$ for every word $z\in\cube L$.
\end{lemma}

\begin{proof}
Let $\mathcal Y$ be the simplex of stars $y$ with total weight $\sum_ay_a=1$, let $B=\prod_r[0,\beta_r]$, and put
\begin{equation*}
\Psi(c,y)=\sum_{a\in\V}y_a\Big(\sum_{r=1}^R\big|c_r-\beta_r[a\in J_r]\big|-\dal\big(z,\occx a\big)\Big)\ ,\qquad c\in B\ ,\ y\in\mathcal Y\ .
\end{equation*}
On $B$ each $|c_r-\beta_r[a\in J_r]|$ is affine in $c$, so $\Psi$ is affine in $c$ and linear in $y$. Its maximum over $\mathcal Y$ is attained at a vertex, the star with $y_a=1$ for one element $a$, where $\Psi(c,y)$ is the left side minus the right side of the row of $a$ in~\eqref{eq:onepoint}. So $c\in\Pz z(Q)$ exactly when $\max_y\Psi(c,y)\le0$. As $B$ and $\mathcal Y$ are compact and convex, $\min_c\max_y\Psi=\max_y\min_c\Psi$ by Sion's minimax theorem~\cite[Corollary~3.3]{Sion_1958}, and it suffices to show $\min_c\Psi(c,y)\le0$ for every $y\in\mathcal Y$. Fix $y$. For each $r$, $\sum_ay_a|c_r-\beta_r[a\in J_r]|=c_ry(\V\setminus J_r)+(\beta_r-c_r)y(J_r)$, whose least value over $c_r\in[0,\beta_r]$ is $\beta_r\min(y(J_r),y(\V\setminus J_r))=\beta_rS_{J_r}(y)$. By~\eqref{eq:occ} and~\eqref{eq:dalpha}, $\sum_ay_a\dal(z,\occx a)=\sum_l\alpha_l\sum_ay_a|z_l-[a\in I_l]|$, and the inner sum is $y(I_l)$ if $z_l=0$ and $y(\V\setminus I_l)$ if $z_l=1$, in both cases at least $S_{I_l}(y)$. Hence
\begin{equation*}
\min_{c\in B}\Psi(c,y)\ \le\ \sum_{r=1}^R\beta_rS_{J_r}(y)-\sum_{l=1}^L\alpha_lS_{I_l}(y)\ =\ -Q\cdot S(y)\ \le\ 0\ ,
\end{equation*}
since $Q$ is valid on the star $y$.
\end{proof}

So at any single bulk piece the RHS terms of a valid inequality can be shared out in fractions that are compatible with the pins. An integer map needs these fractions to have denominators that divide $k$, and the lower bounds of the following sections come from words at which the fractions are forced.

\section{Cover inequalities}\label{sec:cover}

In this section we construct the inequalities on which the lower bounds of this paper rest and determine their scaling spectra exactly. A cover inequality is attached to a family of sets of parties, the blocks, and to a demand for each party, and its spectrum is the set of $k$ for which blocks can be chosen, with multiplicities, so that every party is covered exactly $k$ times its demand (Theorem~\ref{thm:cover}). The inequality is a sum of two kinds of sums of $\MMI$, which we call pieces, so validity and the existence of maps come from adding known maps. The lower side of the spectrum is the mechanism of the paper: at one word of the cube, the contraction conditions between this word and the pins force the counts of every map, divided by $k$, to form a fractional exact cover.

\subsection{Definition}\label{sec:cover-data}\label{sec:cover-pieces}

For $\gamma\in\R^N$ and $X\subseteq\parties$ we write $\gamma(X)=\sum_{i\in X}\gamma_i$.

\begin{definition}[Cover data]\label{def:cover}
Let $N\ge5$. \emph{Cover data} consist of distinct sets $E_1,\dots,E_m\subseteq\parties$, the \emph{blocks}, with $m\ge1$ and $2\le|E_b|\le N-3$, integer \emph{bounds} $\beta_b\ge1$, integer \emph{demands} $r_i\ge0$ for $i\in\parties$, an integer \emph{total} $s\ge0$, and real \emph{weights} $\gamma_i\ge0$ for $i\in\parties$. For $c\in\R^m$ the \emph{coverage} of the party $i$ is $c(i)=\sum_{b\colon i\in E_b}c_b$, and the \emph{cover polytope} is
\begin{equation}\label{eq:s4-Pcov}
\Pcov(E,r)=\Big\{c\in\prod_{b=1}^m[0,\beta_b]\colon\ \sum_bc_b=s\ ,\ \ c(i)=r_i\text{ if }\gamma_i>0\ ,\ \ c(i)\le r_i\text{ if }\gamma_i=0\Big\}\ .
\end{equation}
The data are required to satisfy the following four hypotheses.
\begin{enumerate}[label=\textup{(H\arabic*)},ref=H\arabic*,leftmargin=3.2em]
\item\label{eq:H1} $\gamma(E_b)=D>0$ for every block $E_b$.
\item\label{eq:H2} $\Gamma:=\gamma(\parties)>2D$.
\item\label{eq:H3} $\gamma_i<\Gamma-D$ for every $i\in\parties$.
\item\label{eq:H4} $\Pcov(E,r)\ne\emptyset$.
\end{enumerate}
\end{definition}

The notation $\Pcov(E,r)$ suppresses $\beta$, $s$ and $\gamma$, and of the weights only the set of parties with $\gamma_i=0$ enters it. A point of $k\Pcov(E,r)$ with integer coordinates is a \emph{$k$-fold exact cover}: it takes the block $E_b$ with a multiplicity between $0$ and $k\beta_b$, $ks$ blocks in all, so that every party with $\gamma_i>0$ is covered exactly $kr_i$ times and every party with $\gamma_i=0$ at most $kr_i$ times. So $\spec(\Pcov(E,r))$ (Definition~\ref{def:onepoint}) is the set of $k\ge1$ for which a $k$-fold exact cover exists.

With the sums of bounds over the blocks that avoid given parties, $\beta_{\overline\imath}=\sum_{b\colon i\notin E_b}\beta_b$ and $\beta_{\overline\imath\overline\jmath}=\sum_{b\colon i,j\notin E_b}\beta_b$, put, for distinct $i,j\in\parties$,
\begin{equation}\label{eq:s4-coeff}
a_{ij}=r_i+r_j-s+\beta_{\overline\imath\overline\jmath}\ ,\qquad\rho_i=\beta_{\overline\imath}+2r_i-s\ ,\qquad\mu_i=r_i+\sum_{j\in\parties\setminus i}a_{ij}-\rho_i\ ,\qquad\mu_\pur=\sum_{i\in\parties}r_i-s\ .
\end{equation}
The \emph{cover inequality} of the data is
\begin{equation}\label{eq:cover}
\Cov Er:\qquad\sum_{i\in\parties}r_iS(\parties\setminus i)+\sum_{i<j}a_{ij}S(ij)\ \ge\ \sum_{b=1}^m\beta_bS(\parties\setminus E_b)+\sum_{i\in\parties}\mu_iS(i)+\mu_\pur S(\parties)\ ,
\end{equation}
with terms of coefficient $0$ omitted. The proof of Theorem~\ref{thm:cover} shows that all coefficients are nonnegative. As subsets of $\V$, the LHS terms are pairs, $S(\parties\setminus i)$ being the pair $\{i,\pur\}$, whose coefficient we write $a_{i\pur}:=r_i$. The RHS terms are the single elements of $\V$, with $S(\parties)=S(\pur)$, and the sets $\parties\setminus E_b$, which have at least three elements on either side.

The cover inequalities are built from two kinds of sums of instances of $\MMI$, the pieces. For a set $W\subseteq\V$ with $|W|\ge3$ and $\V\setminus W\ne\emptyset$, and for $i\in\V$ with $N\ge4$, the pieces $\Tp W$ and $\Up i$ are the inequalities
\begin{equation}\label{eq:s4-pieces}
\begin{split}
\Tp W:&\quad\sum_{\{w,w'\}\subseteq W}S(ww')\ \ge\ (|W|-2)\sum_{w\in W}S(w)+S(W)\ ,\\
\Up i:&\quad\sum_{j\in\V\setminus i}S(ij)\ \ge\ (N-2)S(i)+\sum_{j\in\V\setminus i}S(j)\ ,
\end{split}
\end{equation}
where, as everywhere, a set that contains $\pur$ stands for its complement in $\V$, so that $S(w\pur)=S(\parties\setminus w)$ and $S(\pur)=S(\parties)$ for $w\in\parties$. The LHS of $\Tp W$ lists the pairs inside $W$, and for $|W|=3$ the piece is the instance $\MMI(w_1{:}w_2{:}w_3)$. The LHS of $\Up i$ lists the pairs that contain $i$.

\begin{lemma}[Pieces]\label{lem:pieces}
$\Tp W$ and $\Up i$ are sums of instances of $\MMI$, hence valid and superbalanced, and for $k=1$ each has an integer map on its full cube.
\end{lemma}

\begin{proof}
Order $W=\{w_1,\dots,w_{|W|}\}$ and put $A_\tau=\{w_1,\dots,w_\tau\}$. For $3\le q\le|W|$ the terms $S(A_{\tau+1})-S(A_\tau)$ and $S(A_\tau w_q)-S(A_{\tau+1}w_q)$ telescope in the sum
\begin{equation*}
\sum_{\tau=1}^{q-2}\MMI(A_\tau{:}w_{\tau+1}{:}w_q)=\sum_{i<q}S(w_iw_q)-\sum_{i<q}S(w_i)-(q-2)S(w_q)+S(A_{q-1})-S(A_q)\ ,
\end{equation*}
which is the coefficient vector of $\Tp{A_q}$ minus that of $\Tp{A_{q-1}}$, with $\Tp{A_2}:=0$. Summing over $q$ writes $\Tp W$ as a sum of $\MMI$. For $\Up i$ let $j_1,\dots,j_N$ be the elements of $\V\setminus i$ and $A_\tau=\{j_1,\dots,j_\tau\}$. The same telescoping gives $\sum_{\tau=1}^{N-2}\MMI(A_\tau{:}j_{\tau+1}{:}i)=\sum_{q\le N-1}\big(S(j_qi)-S(j_q)\big)-(N-2)S(i)+S(A_{N-1})-S(A_{N-1}i)$, and since $A_{N-1}=\V\setminus\{i,j_N\}$ and $A_{N-1}i=\V\setminus j_N$, the last two terms are $S(ij_N)-S(j_N)$, so the sum is $\Up i$. Validity and superbalance hold for $\MMI$ and are preserved under sums. The maps are in Appendix~\ref{app:cover}.
\end{proof}

\subsection{The cover theorem}\label{sec:cover-theorem}

\begin{theorem}[Cover theorem]\label{thm:cover}
For cover data as in Definition~\ref{def:cover}, the cover inequality $\Cov Er$ has integer coefficients, is superbalanced and valid, and
\begin{equation*}
\spec\big(\Cov Er\big)=\specA\big(\Cov Er\big)=\spec\big(\Pcov(E,r)\big)\ .
\end{equation*}
\end{theorem}

This is Theorem~\ref{thm:main} of the introduction. Both halves of the proof use a point $c$ of the cover polytope. For the upper side, $c$ writes $\Cov Er$ as a nonnegative combination of pieces, so a $k$-fold exact cover writes $k\Cov Er$ as a sum of pieces, whose maps add up to a map. For the lower side, the counts of any map at one word $\zhat$, divided by $k$, are forced to be a point of the cover polytope.

\begin{proof}[Proof: the upper side]
For $c\in\prod_b[0,\beta_b]$ with $\sum_bc_b=s$ and $c(i)\le r_i$ for all $i$, put $\sigma_i=r_i-c(i)\ge0$. Then
\begin{equation}\label{eq:identity}
\Cov Er=\sum_{b=1}^m\Big[(\beta_b-c_b)\Tp{\parties\setminus E_b}+c_b\Tp{E_b\cup\pur}\Big]+\sum_{i\in\parties}\sigma_i\Up i
\end{equation}
as coefficient vectors. The size bounds on the blocks give both $\parties\setminus E_b$ and $E_b\cup\pur$ at least three elements, so the pieces are defined. The identity counts how often each pair and each single element of $\V$ occurs in the pieces (Appendix~\ref{app:cover}). For example, the pair $\{i,\pur\}$, the term $S(\parties\setminus i)$, occurs in $\Tp{E_b\cup\pur}$ for the blocks that contain $i$ and in $\Up i$, with total weight $c(i)+\sigma_i=r_i$.

For a rational point $c\in\Pcov(E,r)$, which exists by~\eqref{eq:H4} since $\Pcov(E,r)$ is a nonempty polytope defined by integer data, all weights in~\eqref{eq:identity} are nonnegative. Every coefficient of $\Cov Er$ is then a sum of nonnegative contributions of pieces, and by Lemma~\ref{lem:pieces} $\Cov Er$ is a nonnegative rational combination of instances of $\MMI$, hence valid and superbalanced. Its coefficients are integers by definition. No term lies on both sides, since the LHS terms are pairs of $\V$ and the RHS terms are single elements or sets with at least three elements on either side.

Let $k\in\spec(\Pcov(E,r))$ and $c\in\Pcov(E,r)$ with $kc$ integral. The weights $k(\beta_b-c_b)$, $kc_b$ and $k\sigma_i=kr_i-kc(i)$ in $k$ times~\eqref{eq:identity} are nonnegative integers, so $k\Cov Er$ is a sum of pieces, with repetitions. Write the map of each piece (Lemma~\ref{lem:pieces}) in the presentation of $\Cov Er$, complementing the bits or counts of a term that is the complement of a term of $\Cov Er$ (Remark~\ref{rem:frames}). A pair in a piece of positive weight has a positive coefficient in $\Cov Er$, so it is an LHS term of $\Cov Er$. Let $n(x)$ be the sum of the maps of the pieces, each evaluated at the bits that $x$ gives to its pairs. The pins of $n$ are the sums of the pins of the pieces, and its ranges are those of $k\Cov Er$, because the RHS terms of a piece are never LHS terms of another, so no coefficient cancels. Flipping the bit of an LHS term $T$ changes the map of each piece containing $T$ by at most $1$ in total, and these pieces, counted with repetition, number $k$ times the coefficient of $T$. So $n$ satisfies the contraction condition along every edge of the cube, which suffices on the full cube~\cite{Bao:2015bfa,Hippelainen:2026paper2}, and $n$ is an integer map for $k\Cov Er$ on the full cube. Hence $\spec(\Pcov(E,r))\subseteq\spec(\Cov Er)\subseteq\specA(\Cov Er)$.
\end{proof}

\begin{proof}[Proof: the lower side]
\emph{The word.} Let $\zhat\in\cube L$ be the word with bit $1$ exactly on the LHS terms $S(\parties\setminus i)$, one for each party with $r_i>0$, and bit $0$ on the pairs $S(ij)$, $i,j\in\parties$. It lies in $\Real(\Cov Er)$ (Definition~\ref{def:real}): two sets $\parties\setminus i$ and $\parties\setminus j$ meet, which is (R1), and no other LHS term contains $\parties\setminus i$, as the pairs are smaller and $S(\parties)$ is no LHS term, which is (R2). If every LHS term is written as a pair of $\V$, the word $\zhat$ becomes $0$ and the occurrence word of $h\in\V$ becomes the set of pairs that contain $h$. In the contraction proof, $\zhat$ labels a bulk piece on the far side of the minimal surface of every pair, away from all boundary regions (Figure~\ref{fig:forcing}). Its distance from the pin of $h$ is the total coefficient of the pairs at $h$,
\begin{equation}\label{eq:s4-dist}
\dal\big(\zhat,\occx h\big)=\sum_{j\in\V\setminus h}a_{hj}=\rho_h+\mu_h\ ,
\end{equation}
by the definition~\eqref{eq:s4-coeff} of $\mu_h$ for $h\in\parties$, and with $\rho_\pur:=s$ for $h=\pur$, since $\sum_ir_i=s+\mu_\pur$.

\emph{The rows.} Let $n$ be an integer map for $k\Cov Er$ on $\Real(\Cov Er)$ or on the full cube. By Lemma~\ref{lem:specincl}, $n(\zhat)/k$ is a point of the one-point polytope $\Pz{\zhat}(\Cov Er)$, which is cut out by the contraction conditions between $\zhat$ and the pins. We determine this polytope. Write its points with coordinates $c_b\in[0,\beta_b]$, the count of $S(\parties\setminus E_b)$, $t_j\in[0,\mu_j]$, the count of $S(j)$ for $j\in\parties$, and $t_\pur\in[0,\mu_\pur]$, which is $\mu_\pur$ minus the count of $S(\parties)$, that is, the count of $S(\pur)$ written as the single $\{\pur\}$ (Remark~\ref{rem:frames}). The pin of a party $h$ gives $S(\parties\setminus E_b)$ the value $\beta_b$ if $h\notin E_b$ and $0$ if $h\in E_b$, gives $S(j)$ the value $\mu_j$ if $j=h$ and $0$ otherwise, and gives $S(\pur)$ the value $0$. The pin of $\pur$ gives all these terms $0$ except $S(\pur)$, which gets $\mu_\pur$. With~\eqref{eq:s4-dist}, the contraction condition between $\zhat$ and the pin of a party $i$, the \emph{row} of $i$, reads
\begin{equation*}
\sum_{b\colon i\in E_b}c_b+\sum_{b\colon i\notin E_b}(\beta_b-c_b)+\sum_{j\in\V\setminus i}t_j+(\mu_i-t_i)\ \le\ \rho_i+\mu_i\ ,
\end{equation*}
and the row of $\pur$ reads $\sum_bc_b+\sum_{j\in\parties}t_j+(\mu_\pur-t_\pur)\le s+\mu_\pur$. With the totals $|c|=\sum_bc_b$ and $|t|=\sum_{a\in\V}t_a$ and the definition~\eqref{eq:s4-coeff} of $\rho_i$, the rows become
\begin{equation}\label{eq:rows}
2\big(c(i)-r_i\big)-\big(|c|-s\big)+|t|-2t_i\ \le\ 0\quad(i\in\parties)\ ,\qquad\big(|c|-s\big)+|t|-2t_\pur\ \le\ 0\ .
\end{equation}
A count $t_a$ of a single-element term is wrong for the pin of every element of $\V$ except $a$, so it enters all rows with the sign $+$ and the row of $a$ with the sign $-$. A block count $c_b$ enters the rows of the parties in $E_b$ and of $\pur$ with the sign $+$, and the rows of the other parties with $-$.

\emph{The weighted sum.} Give the row of a party $i$ the weight $\gamma_i$ and the row of $\pur$ the weight $\gamma_\pur:=\Gamma-2D$, which is positive by~\eqref{eq:H2}, and add the rows. All weights together give $\Gamma+\gamma_\pur=2(\Gamma-D)$. A block count $c_b$ receives the total weight $2\gamma(E_b)-\Gamma+\gamma_\pur=0$, by~\eqref{eq:H1}: the rows in which it enters with $+$, those of $E_b$ and $\pur$, weigh $\gamma(E_b)+\gamma_\pur=\Gamma-D$, as much as the rows of $\parties\setminus E_b$. The constants cancel as well. For a point $c^\circ\in\Pcov(E,r)$, which exists by~\eqref{eq:H4}, $\gamma_ir_i=\gamma_ic^\circ(i)$ for every party, since the two agree where $\gamma_i>0$, so $\sum_i\gamma_ir_i=\sum_bc^\circ_b\gamma(E_b)=Ds$, and the constants add up to $-2Ds+\Gamma s-\gamma_\pur s=0$. What remains are the single counts,
\begin{equation}\label{eq:s4-singles}
\sum_{a\in\V}2\big(\Gamma-D-\gamma_a\big)t_a\ \le\ 0\ .
\end{equation}
Every bracket is positive, since $\gamma_i<\Gamma-D$ by~\eqref{eq:H3} and $\gamma_\pur=\Gamma-2D<\Gamma-D$ by~\eqref{eq:H1}. As the $t_a$ are nonnegative, all vanish. In the language of stars (Definition~\ref{def:star}): at the star with leg weights $\gamma_a$, $a\in\V$, every block term $\parties\setminus E_b$ is tied and every single-element term is light (Figure~\ref{fig:forcing}), and the weighted sum of the rows sees only the light terms.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.5pt},bulk/.style={circle,draw,thick,fill=white,inner sep=2.2pt},cut/.style={citeblue,very thick},loop/.style={citeblue,line cap=round,line width=1.05cm},inner/.style={white,line cap=round,line width=1.05cm-2.4pt}]
\begin{scope}
\draw[cut] (38.6:2.15) circle[radius=0.525cm];
\draw[loop] (-64.3:2.15)--(-115.7:2.15); \draw[inner] (-64.3:2.15)--(-115.7:2.15);
\draw[loop] (141.4:2.15)--(90:2.15); \draw[inner] (141.4:2.15)--(90:2.15);
\foreach \l/\a in {A/38.6,B/-12.9,C/-64.3,D/-115.7,E/-167.1,F/141.4} {\draw (0,0)--(\a:2); \node[pt] at (\a:2) {}; \node at (\a:2.32) {$\l$}; \node at (\a+11:1.0) {\scriptsize$1$};}
\draw[line width=1.3pt] (0,0)--(90:2); \node[pt] at (90:2) {}; \node at (90:2.32) {$\pur$}; \node at (90+10:1.0) {\scriptsize$2$};
\node[right] at (38.6:2.75) {\small$S(A)$:\ $1$};
\node[below] at (-90:2.65) {\small$S(CD)$:\ $2$};
\node[left] at (141.4:2.8) {\small$S(ABCDE)$:\ $3$};
\node[bulk] at (0,0) {};
\node at (-38.6:0.48) {\small$\zhat$};
\node at (0,-3.75) {\small(a)};
\end{scope}
\begin{scope}[shift={(7.7,0)}]
\fill[gray!22] (115.7:2.5) to[bend left=4] (-38.6:2.5) to[bend left=52] (115.7:2.5);
\foreach \l/\a/\b in {A/38.6/47.6,B/-12.9/-3.9,C/-64.3/-73.3,D/-115.7/-106.7,E/-167.1/-158.1,F/141.4/149.4} {\draw (0,0)--(\a:2); \node[pt] at (\a:2) {}; \node at (\a:2.32) {$\l$}; \node at (\b:1.7) {\scriptsize$1$};}
\draw[line width=1.3pt] (0,0)--(90:2); \node[pt] at (90:2) {}; \node at (90:2.32) {$\pur$}; \node at (83:1.7) {\scriptsize$2$};
\draw[cut] (115.7:2.5) to[bend left=4] (-38.6:2.5);
\draw[cut] (-38.6:2.5) to[bend left=52] (115.7:2.5);
\node[right] at (-38.6:2.55) {\small$S(CDEF)$};
\node[bulk] at (0,0) {};
\node at (-38.6:0.48) {\small$\zhat$};
\node at (0,-3.75) {\small(b)\ \ $2+1+1=4=1+1+1+1$};
\end{scope}
\end{tikzpicture}
\caption{The star of the two-triangle cover inequality $C_2$, with legs of weight $\gamma_i=1$ to the parties and $\gamma_\pur=\Gamma-2D=2$ to the purifier, whose bulk vertex carries the word $\zhat$. (a) Pairs and single elements of $\V$ are light, as shown for $S(A)$, $S(CD)$ and $S(ABCDE)=S(F\pur)$: their cheapest cuts, drawn around $A$, $CD$ and $F\pur$, weigh $1$, $2$ and $3$ and leave the bulk vertex outside. (b) The term $S(CDEF)$ of the block $AB$ is tied: the cut through the legs of $A,B,\pur$ and the cut through the legs of $C,D,E,F$ both weigh $4=\Gamma-D$, and the same holds for the other five block terms.}\label{fig:forcing}
\end{figure}

\emph{The exact cover.} With $t=0$ the left side of every row in~\eqref{eq:rows} is nonpositive, and their weighted sum vanishes identically, so every row of positive weight is an equality. The row of $\pur$ gives $|c|=s$, then the row of a party with $\gamma_i>0$ gives $c(i)=r_i$, and that of a party with $\gamma_i=0$ gives $c(i)\le r_i$. So $c\in\Pcov(E,r)$, and conversely every $c\in\Pcov(E,r)$ with $t=0$ satisfies~\eqref{eq:rows}. Hence
\begin{equation}\label{eq:s4-onepoint}
\Pz{\zhat}\big(\Cov Er\big)=\big\{(c,t)\colon c\in\Pcov(E,r)\ ,\ t=0\big\}\ ,
\end{equation}
where $t=0$ means count $0$ on every $S(j)$ and count $\mu_\pur$ on $S(\parties)$. For the map $n$, the point $c=(n_b(\zhat)/k)_b$ lies in $\Pcov(E,r)$ and $kc$ is integral, so $k\in\spec(\Pcov(E,r))$. With the upper side, $\spec(\Pcov(E,r))\subseteq\spec(\Cov Er)\subseteq\specA(\Cov Er)\subseteq\spec(\Pcov(E,r))$.
\end{proof}

The determination~\eqref{eq:s4-onepoint} of the one-point polytope holds for real points: every real point of $\Pz{\zhat}(\Cov Er)$ has the count $0$ at every term $S(j)$, $j\in\parties$, the count $\mu_\pur$ at $S(\parties)$, and block counts that form a point of $\Pcov(E,r)$. Section~\ref{sec:irreducible} uses this. Integrality enters the lower side only at the last step, through the integrality of $kc$.

\begin{remark}[What the hypotheses do]\label{rem:hyp}
The size bounds $2\le|E_b|\le N-3$ make the pieces in~\eqref{eq:identity} defined and keep every term on one side, since a block with one or with $N-2$ elements would make $S(\parties\setminus E_b)$ a set $\parties\setminus i$ or a pair, which are LHS terms. Hypothesis~\eqref{eq:H1} cancels the block counts in the weighted sum,~\eqref{eq:H2} gives the row of $\pur$ a positive weight and with it $|c|=s$,~\eqref{eq:H3} removes the single counts, and~\eqref{eq:H4} gives validity through~\eqref{eq:identity} and cancels the constants. Distinctness of the blocks is a convention, since equal blocks can be merged into one with the sum of their bounds.
\end{remark}

\begin{remark}[Split LHS]\label{rem:split}
The spectrum of a cover inequality stays the same when the LHS is split into unit copies as well, so the scaling is no effect of the merged LHS. One direction holds for every inequality (Lemma~\ref{lem:addition}). Conversely, for $k\in\spec(\Pcov(E,r))$ the LHS terms of the pieces in $k$ times~\eqref{eq:identity} are pairs with coefficient $1$ and are RHS terms of no piece, so giving each piece its own copies of its pairs turns the sum of the piece maps into a product of maps with both sides split. For the sums of Theorem~\ref{thm:overlap} the same holds summand by summand. With both sides split, $C_2$ of Example~\ref{ex:C2} thus has no contraction map and $2C_2$ has one, and the same holds for $\Ir d$ and $d\Ir d$ of Proposition~\ref{prop:spectra}. This differs from an empirical remark in~\cite{Grimaldi:2026lbq}, made in a discussion of primitive inequalities, that multiplication by an integer produces no map of this form where there was none. The inequalities here define no facets. The RHS must stay split: with one bit of weight $k\beta_b$ per term, the count of $S(\parties\setminus E_b)$ is $0$ or $k\beta_b$, so a forced coordinate $0<c_b<\beta_b$, such as the coordinates $\frac12$ of Example~\ref{ex:C2}, excludes every $k$.
\end{remark}

\subsection{Two examples}\label{sec:cover-examples}

\begin{example}[The two-triangle cover inequality]\label{ex:C2}
Let $N=6$, with parties $A,\dots,F$, and let the blocks be the six edges $AB$, $AC$, $BC$, $DE$, $DF$, $EF$ of the triangles $ABC$ and $DEF$ (Figure~\ref{fig:covers}), with $\beta_b=1$, $r_i=1$, $s=3$ and $\gamma_i=1$ for all parties. Then $D=2$ and $\Gamma=6$, so~\eqref{eq:H1}--\eqref{eq:H3} hold, and the point with all coordinates $\frac12$ covers every party once with total $3$, which is~\eqref{eq:H4}. Here $a_{ij}+1$ is the number of edges disjoint from $\{i,j\}$, so $a_{ij}=2$ if $ij$ is an edge and $a_{ij}=1$ if $i$ and $j$ lie in different triangles, and $\rho_i=3$, $\mu_i=5$, $\mu_\pur=3$. With a set of parties standing for its entropy, the cover inequality $C_2:=\Cov Er$ is
\begin{equation}\label{eq:C2}
\begin{split}
&2\big(AB+AC+BC+DE+DF+EF\big)\\
&\quad+\big(AD+AE+AF+BD+BE+BF+CD+CE+CF\big)\\
&\quad+\big(ABCDE+ABCDF+ABCEF+ABDEF+ACDEF+BCDEF\big)\\
&\qquad\ge\ ABCD+ABCE+ABCF+ADEF+BDEF+CDEF\\
&\qquad\quad+5\big(A+B+C+D+E+F\big)+3ABCDEF\ ,
\end{split}
\end{equation}
with $L=21$ and $R=13$ terms. The word $\zhat$ has bit $1$ on the six five-party terms. Let $c_{AB}$ be the count of $S(CDEF)$, the term of the block $AB$, and so on. The pin of $A$ gives the terms of the blocks $AB$ and $AC$ the value $0$ and the other four the value $1$, and $\dal(\zhat,\occx A)=2+2+1+1+1+1=8$, from $AB$, $AC$, $AD$, $AE$, $AF$ and $BCDEF$, so the row of $A$ is
\begin{equation*}
c_{AB}+c_{AC}+(1-c_{BC})+(1-c_{DE})+(1-c_{DF})+(1-c_{EF})+|t|-2t_A+5\ \le\ 8\ .
\end{equation*}
The row of $\pur$, at distance $6$, is $\sum_bc_b+|t|-2t_\pur+3\le6$. Add the six party rows and twice the row of $\pur$ ($\gamma_i=1$, $\gamma_\pur=2$): each $c_b$ enters with $+1$ from its two parties, $-1$ from the four others and $+2$ from $\pur$, the constants are $60$ on both sides, and $6(t_A+\dots+t_F)+4t_\pur\le0$ remains. So $t=0$, every row is an equality, and $c_{AB}+c_{AC}=c_{AB}+c_{BC}=c_{AC}+c_{BC}=1$ gives $c_{AB}=c_{AC}=c_{BC}=\frac12$, and likewise on $DEF$. Thus
\begin{equation*}
\spec(C_2)=\specA(C_2)=\{2,4,6,\dots\}\ .
\end{equation*}
At $k=1$ the obstruction is that a triangle has no perfect matching, while twice a triangle has one, each edge taken once. At $k=2$ the identity~\eqref{eq:identity} with $c=\frac12$ reads $2C_2=\sum_{ij}\big[\Tp{\parties\setminus\{i,j\}}+\MMI(i{:}j{:}\pur)\big]$, the sum over the six edges, and the sum of the maps of these twelve pieces is an integer map for $2C_2$ on the full cube, which at $\zhat$ gives every block term the count $1$.
\end{example}

\begin{example}[The hexagon cover inequality]\label{ex:C3}
Let $N=7$, with parties $A,\dots,G$. Number $A,\dots,F$ by $0,\dots,5$ modulo $6$ and let the blocks be the triples $E_p=\{p,p+1,p+3\}$, that is, $ABD$, $BCE$, $CDF$, $ADE$, $BEF$, $ACF$ (Figure~\ref{fig:covers}). The party $G$ lies in no block. Take $\beta_b=1$, $r_i=1$ for $i=A,\dots,F$, $r_G=0$, $s=2$ and $\gamma_i=1$ for all seven parties. Then $D=3$, $\Gamma=7$, $\gamma_\pur=1$,~\eqref{eq:H1}--\eqref{eq:H3} hold, and the point with all coordinates $\frac13$ gives~\eqref{eq:H4}. Among $A,\dots,F$, $a_{ij}$ is the number of blocks containing $i$ and $j$, which is $2$ for $AD$, $BE$, $CF$ and $1$ for the other twelve pairs, and $a_{iG}=2$, $\mu_i=6$, $\mu_G=8$, $\mu_\pur=4$. The cover inequality $C_3:=\Cov Er$, with $L=27$ and $R=14$, is
\begin{equation}\label{eq:C3}
\begin{split}
&2\big(AD+BE+CF\big)+2\big(AG+BG+CG+DG+EG+FG\big)\\
&\quad+\big(AB+AC+AE+AF+BC+BD+BF+CD+CE+DE+DF+EF\big)\\
&\quad+\big(ABCDEG+ABCDFG+ABCEFG+ABDEFG+ACDEFG+BCDEFG\big)\\
&\qquad\ge\ CEFG+ADFG+ABEG+BCFG+ACDG+BDEG\\
&\qquad\quad+6\big(A+B+C+D+E+F\big)+8G+4ABCDEFG\ .
\end{split}
\end{equation}
A point of $\Pcov(E,r)$ covers each $q\in\{0,\dots,5\}$ once, $c_q+c_{q-1}+c_{q+3}=1$. Subtracting the equation of $q+3$ gives $c_{q-1}=c_{q+2}$, so $c_p=c_{p+3}$, and the system becomes $2c_0+c_2=2c_1+c_0=2c_2+c_1=1$, of determinant $9$, with the unique solution $\frac13$. By Theorem~\ref{thm:cover},
\begin{equation*}
\spec(C_3)=\specA(C_3)=\{3,6,9,\dots\}\ .
\end{equation*}
For the consecutive triples $\{p,p+1,p+2\}$ the blocks $ABC$ and $DEF$ form an exact cover, and the spectrum of their cover inequality contains $1$.
\end{example}

Some cover inequalities also occur, in other terms, in two recent works. The superbalanced seven-party inequality in Appendix~A of~\cite{Grimaldi:2026sxp}, which has no contraction map at $k=1$, is the cover inequality of the blocks $136$, $145$, $235$ and $246$ with all bounds and weights $1$, the demands $1$ for the parties $1,\dots,6$ and $0$ for $7$, and the total $2$. Its cover polytope is the single point with all coordinates $\frac12$, so both its spectra are $\{2,4,6,\dots\}$. Two families of superbalanced inequalities in the library~\cite{Martin_2026} are cover inequalities as well, and the spectra stated there agree with Theorem~\ref{thm:cover}: one is built from a matrix with entries $\pm1$, each column giving a block with one party from each of the pairs attached to the rows, and the other, with blocks of three parties, has as its spectrum the additive set generated by given integers $g_1,\dots,g_t\ge2$.

\subsection{Hardness}\label{sec:hard}

By Theorem~\ref{thm:cover}, the question whether $k$ times a cover inequality has an integer map is the question whether its blocks admit a $k$-fold exact cover. For $k=1$ this is an exact cover problem. We now choose the blocks so that the cover polytope always contains the point with all coordinates $\frac13$, so that $3$ lies in the spectrum, while $1$ lies in it exactly when an exact cover exists. The exact cover problem for triples in which every element lies in exactly three triples is NP-complete by Theorem~A.1 of~\cite{Gonzalez_1985}, so deciding whether the least scaling is $1$ is NP-hard already when it is known to be at most $3$. Hardness statements of the same shape, in which integral solutions for multiples of the target are given and the question concerns the target itself, are given for integer decomposition problems of polytopes in~\cite{Qu_2026}.

\begin{theorem}[Hardness]\label{thm:np}
Let $n\ge3$, $N=3n$, and let $E_1,\dots,E_{3n}$ be distinct three-element subsets of $\parties$ such that every party lies in exactly three of them. With $\beta_b=1$ for every block, $r_i=1$ and $\gamma_i=1$ for every party, and $s=n$, these are cover data, and their cover inequality is
\begin{equation}\label{eq:s5-ineq}
\begin{split}
&\sum_{i\in\parties}S(\parties\setminus i)+\sum_{i<j}\big(2n-4+\nu_{ij}\big)S(ij)\\
&\qquad\ge\ \sum_{b=1}^{3n}S(\parties\setminus E_b)+\big(6n^2-16n+12\big)\sum_{i\in\parties}S(i)+2nS(\parties)\ ,
\end{split}
\end{equation}
where $\nu_{ij}$ is the number of blocks that contain both $i$ and $j$. Its spectra $\spec(\Cov Er)=\specA(\Cov Er)$ contain $3$, and they contain $1$ if and only if $n$ of the blocks are pairwise disjoint, that is, form an exact cover of $\parties$. Consequently, deciding for an inequality~\eqref{eq:s5-ineq} whether $\kmin=1$ or $\kmin\in\{2,3\}$ is NP-hard, and the same holds for $\kminA$.
\end{theorem}

\begin{proof}
Every block has $\gamma(E_b)=3=D$, and $\Gamma=3n>6=2D$, $\gamma_i=1<3n-3=\Gamma-D$ and $2\le3\le N-3$, so the size bounds and~\eqref{eq:H1}--\eqref{eq:H3} hold. The point $c$ with all coordinates $\frac13$ covers every party $3\cdot\frac13=1$ time and has total $n$, which is~\eqref{eq:H4}. For the coefficients~\eqref{eq:s4-coeff}: a block avoids both $i$ and $j$ unless it contains one of them, and $3+3-\nu_{ij}$ blocks do, so $a_{ij}=2-n+(3n-6+\nu_{ij})=2n-4+\nu_{ij}$. Further $\rho_i=(3n-3)+2-n=2n-1$, and $\sum_{j\ne i}\nu_{ij}=6$ because each of the three blocks at $i$ contains two other parties, so $\mu_i=1+(3n-1)(2n-4)+6-(2n-1)=6n^2-16n+12$, and $\mu_\pur=3n-n=2n$. This is~\eqref{eq:s5-ineq}.

By Theorem~\ref{thm:cover} both spectra equal $\spec(\Pcov(E,r))$. It contains $3$, as $3c$ is integral. An integer point of $\Pcov(E,r)$ is a $0/1$ vector that covers every party exactly once, so $1\in\spec(\Pcov(E,r))$ if and only if the blocks contain an exact cover. The triples in the instances of the problem of~\cite{Gonzalez_1985} may be taken distinct. The construction in the proof of Theorem~A.1 there starts from triples of which at most three contain the same element, and deleting repeated ones preserves this and the existence of an exact cover. It then takes disjoint copies and adds triples that each contain a new element, or returns one fixed family of six distinct triples, so its triples are again distinct. The instances with $n\le2$ are then finitely many. For $n\ge3$ the inequality~\eqref{eq:s5-ineq} has $N+\binom N2$ LHS and $2N+1$ RHS terms, with coefficients of size $O(N^2)$, and is written down in time polynomial in $N$. So an algorithm that decides $\kmin=1$, or $\kminA=1$, for the inequalities~\eqref{eq:s5-ineq} in polynomial time decides that problem in polynomial time.
\end{proof}

Theorem~\ref{thm:np} concerns finding maps for $k=1$, given an inequality of this family, in the presentation of Definition~\ref{def:countmap} and, by Remark~\ref{rem:split}, equally with both sides split. The complexity of deciding validity, the subject of Problem~2 of~\cite{Avis:2021xnz}, is a different question, since the inequalities~\eqref{eq:s5-ineq} are valid by construction.

\section{An inequality with least scaling \texorpdfstring{$N^{(1/2-o(1))N}$}{N\^{}((1/2-o(1))N)}}\label{sec:single}

By Theorem~\ref{thm:cover}, the least scaling of a cover inequality is the least $k$ for which its blocks admit a $k$-fold exact cover. It is large if one coordinate takes the same value at every point of the cover polytope and this value has a large denominator, since a $k$-fold exact cover divided by $k$ is such a point. We build such cover data from a matrix with entries $\pm1$ whose kernel vector has a large ratio between its entries, and with the matrices of Alon and V\~u this gives, for every large $N$, one valid superbalanced inequality on $N$ parties with least scaling $N^{(1/2-o(1))N}$ (Theorem~\ref{thm:single}).

For an $\ell\times(\ell+1)$ matrix $B$ of rank $\ell$ the kernel is a line, and following~\cite{Alon_1997} we write $\xi(B)=\max|x_i/x_j|$, the maximum over the indices with $x_j\ne0$, for any nonzero $x$ with $Bx=0$. The input from the literature is Proposition~3.4.3 of~\cite{Alon_1997}, where logarithms are to base $2$.

\begin{proposition}[Alon and V\~u~\cite{Alon_1997}]\label{prop:s6-alonvu}
For every $n$, there is a $(0,1)$ $n\times(n+1)$ matrix $B$ of rank $n$ such that $\xi(B)\ge2^{\frac12n\log_2n-n(2+o(1))}$. There is also a $(-1,1)$ matrix with the same property.
\end{proposition}

\begin{theorem}[A single inequality]\label{thm:single}
Let $B$ be an $\ell\times(\ell+1)$ matrix with entries $\pm1$ and rank $\ell\ge2$, and let $p=\lceil\log_2(\ell+2)\rceil$. There are cover data on $N=\ell+3p+2$ parties, explicit in terms of $B$, with $\beta_b=1$ for every block and $\gamma_i>0$ for every party, and an integer $d\ge\xi(B)/2$ that divides every element of $\spec(\Cov Er)=\specA(\Cov Er)$. In particular $\xi(B)/2\le\kminA(\Cov Er)=\kmin(\Cov Er)<\infty$. Consequently, for every $N\ge10$ there is a valid superbalanced cover inequality $C$ on $N$ parties with
\begin{equation}\label{eq:s6-growth}
\log_2\kmin(C)=\log_2\kminA(C)\ \ge\ \frac N2\log_2N-\big(2+o(1)\big)N\ ,
\end{equation}
that is, $\kmin(C)\ge N^{(1/2-o(1))N}$, where $o(1)\to0$ as $N\to\infty$.
\end{theorem}

\subsection{The construction}\label{sec:single-blocks}

The idea is the following. Let $w$ span the kernel of $B$, and for a sign vector $v\in\{\pm1\}^{\ell+1}$ let $v^-=\{j\colon v_j=-1\}$. The indicator vector of $v^-$ is $\frac12(\mathbf1-v)$, with $\mathbf1$ the vector of ones, so
\begin{equation}\label{eq:s6-wsum}
w(v^-)=\sum_{j\in v^-}w_j=\tfrac12\big(w\cdot\mathbf1-w\cdot v\big)\ .
\end{equation}
This is $\frac12w\cdot\mathbf1$ if $v$ or $-v$ is a row of $B$, and $\frac12(w\cdot\mathbf1-\|w\|_1)$ for the sign vector $\varepsilon$ of $w$, with $\varepsilon_j=1$ where $w_j\ge0$ and $\varepsilon_j=-1$ where $w_j<0$, since $w\cdot\varepsilon=\|w\|_1=\sum_j|w_j|$. The columns of $B$ are parties, and every block meets them in $v^-$ with $\pm v$ a row of $B$, except one block $E_0$, which meets them in $\varepsilon^-$. Adding the coverage equations $c(j)=r_j$ of the columns with the weights $w_j$ gives $w\cdot r=\frac12(w\cdot\mathbf1)s-\frac12\|w\|_1c_0$, so the coordinate $c_0$ of $E_0$ is the same at every point of the cover polytope. We choose the demands so that $c_0$ differs by an integer from $-2w_{j_0}/\|w\|_1$, where $|w_{j_0}|$ is the smallest nonzero $|w_j|$. The denominator of this number is at least $\|w\|_1/(2|w_{j_0}|)\ge\xi(B)/2$. Extra parties do the rest. They pad all blocks to one weight $D$, as~\eqref{eq:H1} requires, and a few blocks that differ only in their extra parties make it possible to choose the demands as integers (Lemma~\ref{lem:span}).

From now on $B$, $\ell$ and $p$ are as in Theorem~\ref{thm:single}, $u_1,\dots,u_\ell\in\{\pm1\}^{\ell+1}$ are the rows of $B$, $w\in\Z^{\ell+1}$ spans the kernel and has coprime entries, and $\varepsilon$ is its sign vector. So $\xi(B)$ is the largest $|w_j|$ divided by the smallest nonzero $|w_j|$, and $\ell+2\le2^p$ and $p\ge2$. For a set $X$ of parties, $\mathbf1_X\in\Q^N$ is its indicator vector, $\mathbf1_i=\mathbf1_{\{i\}}$, and $x(X)=\sum_{i\in X}x_i$ for $x\in\Q^N$. The restriction of a vector on the parties to the columns is read as a vector in $\Q^{\ell+1}$, and $w$ is extended by $0$ to the other parties.

The parties are the $\ell+1$ \emph{columns} $j=1,\dots,\ell+1$ with $\gamma_j=1$, the $3p$ \emph{extras} $e_{t,1},e_{t,2},e_{t,3}$ of the \emph{levels} $t=0,\dots,p-1$ with $\gamma_{e_{t,\kappa}}=2^t$, and one party $g$ that lies in no block, with $\gamma_g=2D$, where $D=|u_1^-|+2^p-1$. So $N=\ell+3p+2$. A \emph{padding} of a sign vector $v$ is a set of extras of weight $D-|v^-|$. It exists, since $|v^-|\le\ell+1\le2^p-1\le D\le2(2^p-1)$: we split $D-|v^-|$ into three integers in $[0,2^p-1]$ and take for the $\kappa$-th of them the extras $e_{t,\kappa}$ at the binary digits $t$ that are $1$. The blocks, all with bound $1$, are
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item\label{it:s6-rows} $E_i=u_i^-\cup P_i$ for $i=1,\dots,\ell$, with a padding $P_i$ of $u_i$, where $P_1=\{e_{0,1},\dots,e_{p-1,1}\}$;
\item\label{it:s6-neg} $E'=(-u_1)^-\cup P'$ with a padding $P'$ of $-u_1$;
\item\label{it:s6-sign} $E_0=\varepsilon^-\cup P_0$ with a padding $P_0$ of $\varepsilon$;
\item\label{it:s6-swaps} $3p-1$ sets obtained from $E_1$ by exchanging extras of equal weight: for $t=0,\dots,p-1$ and $\kappa=2,3$ the \emph{swap} that replaces $e_{t,1}$ by $e_{t,\kappa}$, and for $t=0,\dots,p-2$ the \emph{link} that replaces $e_{t+1,1}$ by $e_{t,2},e_{t,3}$.
\end{enumerate}
We index by the blocks, writing $c_E$ for the coordinate of a block $E$, $c_0=c_{E_0}$, and $v_E$ for the sign vector with $v_E^-$ the set of columns of $E$. So $v_E=u_1$ for the blocks~\ref{it:s6-swaps}, and $v_E=\pm u_i$ for every block except $E_0$.

All $\ell+3p+1$ blocks weigh $D$, which is~\eqref{eq:H1}. They are distinct: the rows are linearly independent, so $u_i\ne\pm u_{i'}$ for $i\ne i'$ and $-u_1\ne u_i$, and $\varepsilon\ne\pm u_i$ because $w\cdot\varepsilon>0=w\cdot u_i$, so the blocks~\ref{it:s6-rows}--\ref{it:s6-sign} have different columns, and those of~\ref{it:s6-swaps} differ from $E_1$ and from each other in their extras. A party other than $g$ weighs at most $2^{p-1}<D$, so $|E|\ge2$. The parties other than $g$ weigh $\Gamma_0=(\ell+1)+3(2^p-1)$, and those outside a block weigh $\Gamma_0-D\ge2(2^p-1)>2^{p-1}$, so at least two of them and $g$ lie outside, and $|E|\le N-3$. Finally $\Gamma=\Gamma_0+2D>2D$, which is~\eqref{eq:H2}, and $\gamma_g=2D<\Gamma-D$ as $\Gamma_0>D$, while the other weights are below $D<\Gamma-D$, which is~\eqref{eq:H3}.

\begin{lemma}[Span]\label{lem:span}
Let $j_0$ be a column with $|w_{j_0}|$ the smallest nonzero $|w_j|$. There are rational numbers $\lambda_E$, one for each block, with $\sum_E\lambda_E=0$ and
\begin{equation}\label{eq:s6-span}
\sum_{E}\lambda_E\mathbf1_{E}=\mathbf1_{j_0}-\mathbf1_{e_{0,1}}\ .
\end{equation}
\end{lemma}

\begin{proof}
The rows span the hyperplane of $\Q^{\ell+1}$ orthogonal to $w$, which does not contain $\varepsilon$, so $u_1,\dots,u_\ell,\varepsilon$ is a basis. Choose $\lambda_E$ for $E=E_1,\dots,E_\ell,E_0$ with $\sum_E\lambda_Ev_E=-2\mathbf1_{j_0}$, and $\lambda_E=0$ for the other blocks. Adding the same number to $\lambda_{E_1}$ and $\lambda_{E'}$ leaves $\sum_E\lambda_Ev_E$ unchanged and changes $\sum_E\lambda_E$ by twice that number, so we may take $\sum_E\lambda_E=0$. On the columns the left side of~\eqref{eq:s6-span} is then $\frac12(\sum_E\lambda_E)\mathbf1-\frac12\sum_E\lambda_Ev_E=\mathbf1_{j_0}$. Let $\delta$ be its restriction to the extras. Every block weighs $D$, so $\gamma\cdot\sum_E\lambda_E\mathbf1_E=D\sum_E\lambda_E=0$, hence $\gamma\cdot\delta=-1$, and $\delta+\mathbf1_{e_{0,1}}$ lies in the space $H$ of vectors on the extras with $\gamma$-weight $0$, of dimension $3p-1$. The differences $\mathbf1_E-\mathbf1_{E_1}$ for the blocks~\ref{it:s6-swaps} are $\mathbf1_{e_{t,\kappa}}-\mathbf1_{e_{t,1}}$ for the swaps and $\mathbf1_{e_{t,2}}+\mathbf1_{e_{t,3}}-\mathbf1_{e_{t+1,1}}$ for the links. They lie in $H$ and are linearly independent: the $2p$ swap differences are, and modulo their span, where the three extras of a level $t$ become one vector $f_t$, the links give the independent vectors $2f_t-f_{t+1}$, $t=0,\dots,p-2$. So they are a basis of $H$, and $\delta+\mathbf1_{e_{0,1}}=\sum_E\eta_E(\mathbf1_E-\mathbf1_{E_1})$ over the blocks~\ref{it:s6-swaps}. Replacing $\lambda_E$ by $\lambda_E-\eta_E$ for these blocks and $\lambda_{E_1}$ by $\lambda_{E_1}+\sum_E\eta_E$ keeps $\sum_E\lambda_E=0$ and the columns, and turns the extras part into $-\mathbf1_{e_{0,1}}$. The party $g$ has the entry $0$ on both sides.
\end{proof}

With $\lambda$ as in Lemma~\ref{lem:span} we put
\begin{equation}\label{eq:s6-point}
c_E=\lambda_E-\lfloor\lambda_E\rfloor\ ,\qquad s=\sum_Ec_E\ ,\qquad r_i=c(i)\quad(i\in\parties)\ .
\end{equation}
Every $c_E$ differs from $\lambda_E$ by an integer. So $s$ differs by an integer from $\sum_E\lambda_E=0$, and $r_i$ differs by an integer from $\sum_{E\ni i}\lambda_E$, which is itself an integer by~\eqref{eq:s6-span}. Hence $s$ and the $r_i$ are integers, and they are nonnegative because the $c_E$ are, and $c\in[0,1)^m$ is a point of $\Pcov(E,r)$, which is~\eqref{eq:H4}. This completes the cover data.

\begin{lemma}[Constant block]\label{lem:constant}
Every point $c'$ of $\Pcov(E,r)$ has
\begin{equation}\label{eq:s6-constant}
c'_0=\frac{(w\cdot\mathbf1)s-2w\cdot r}{\|w\|_1}=c_0\ ,
\end{equation}
and $c_0+2w_{j_0}/\|w\|_1$ is an integer. Hence $\den(c_0)\ge\xi(B)/2$.
\end{lemma}

\begin{proof}
All weights are positive, so $c'(j)=r_j$ for every column $j$, and $w\cdot r=\sum_Ec'_Ew(v_E^-)$. By~\eqref{eq:s6-wsum}, $w(v_E^-)=\frac12w\cdot\mathbf1$ for $E\ne E_0$ and $w(\varepsilon^-)=\frac12(w\cdot\mathbf1-\|w\|_1)$, which with $\sum_Ec'_E=s$ gives~\eqref{eq:s6-constant}. On the columns,~\eqref{eq:s6-span} with $\sum_E\lambda_E=0$ reads $\sum_E\lambda_Ev_E=-2\mathbf1_{j_0}$. Its scalar product with $w$ is $\lambda_{E_0}\|w\|_1=-2w_{j_0}$, and $c_0-\lambda_{E_0}$ is an integer. So $\den(c_0)=\den(x)$ for $x=2|w_{j_0}|/\|w\|_1$, and a positive rational $x$ has $\den(x)\ge1/x$, so $\den(c_0)\ge\|w\|_1/(2|w_{j_0}|)\ge\max_j|w_j|/(2|w_{j_0}|)=\xi(B)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single}]
By Theorem~\ref{thm:cover}, $\Cov Er$ is valid and superbalanced and $\spec(\Cov Er)=\specA(\Cov Er)=\spec(\Pcov(E,r))$. If $kc'$ is integral for some $c'\in\Pcov(E,r)$, then $kc_0=kc'_0\in\Z$ by Lemma~\ref{lem:constant}, so $d=\den(c_0)$, which is at least $\xi(B)/2$, divides $k$. The spectrum contains the least common denominator of the coordinates of $c$.

For the second part let $N\ge10$ and let $\ell$ be the largest integer with $f(\ell)=\ell+3\lceil\log_2(\ell+2)\rceil+2\le N$. Then $\ell\ge2$, and $N-f(\ell)\le3$, since $f$ grows by at most $4$ in each step, so $\ell\ge N-3\log_2N-O(1)$. Take for $B$ a $\pm1$ matrix of Proposition~\ref{prop:s6-alonvu} with $n=\ell$, and add to its cover data $N-f(\ell)$ parties of weight $1$ and demand $0$ that lie in no block. These keep the hypotheses, as $\Gamma$ only grows and $1<D$, and leave $\Pcov(E,r)$ unchanged, so the first part holds for the cover inequality $C$ of the enlarged data on $N$ parties. As $\ell\le N$ and $\ell\log_2\ell\ge N\log_2N-O((\log_2N)^2)$,
\begin{equation*}
\log_2\kmin(C)\ \ge\ \log_2\den(c_0)\ \ge\ \frac\ell2\log_2\ell-\big(2+o(1)\big)\ell-1\ \ge\ \frac N2\log_2N-\big(2+o(1)\big)N\ .\qedhere
\end{equation*}
\end{proof}

\begin{remark}\label{rem:s6-block}
For every $N\ge10$ the cover data of the inequality $C$ of~\eqref{eq:s6-growth} have $\beta_b=1$ for every block and $\gamma_i>0$ for every party, and the block $E_0$ has the same coordinate $c_0$ at every point of $\Pcov(E,r)$ (Lemma~\ref{lem:constant}), with $\log_2\den(c_0)$ at least the right side of~\eqref{eq:s6-growth}. The proof of Theorem~\ref{thm:irred} uses this block.
\end{remark}

Appendix~\ref{sec:single-example} works out the construction for a matrix with $\ell=5$, and Appendix~\ref{sec:irreducible-table} lists larger denominators that a computer search finds for small $N$.

\subsection{An upper bound}\label{sec:single-cap}

The cover polytope is cut out by equations with coefficients $0$ and $1$, one for each party and one for the total, so its vertices have bounded denominators. Let $\Dmax(n)$ be the largest absolute value of the determinant of an $n\times n$ matrix with entries $0$ and $1$.

\begin{proposition}[Upper bound]\label{prop:singlecap}
For cover data on $N$ parties, $\kminA(\Cov Er)=\kmin(\Cov Er)\le\Dmax(N+1)\le N^{N/2}$.
\end{proposition}

\begin{proof}
Let $c$ be a vertex of the nonempty polytope $\Pcov(E,r)$ and $F$ the set of blocks with $0<c_b<\beta_b$. The other coordinates are integers, and with them fixed, $c_F$ is the unique solution of those conditions $\sum_bc_b=s$ and $c(i)=r_i$ or $c(i)\le r_i$ that hold with equality at $c$. So $|F|$ of these at most $N+1$ equations, with coefficients $0$ and $1$ and integer right sides after the integer coordinates are moved there, form a nonsingular system $Mc_F=y$, with $\det M=1$ if $F$ is empty. By Cramer's rule $|\det M|c$ is integral, and $|\det M|\le\Dmax(|F|)\le\Dmax(N+1)$, since bordering a matrix with a diagonal entry $1$ keeps its determinant. So $|\det M|\in\spec(\Pcov(E,r))$, which is both spectra of $\Cov Er$ by Theorem~\ref{thm:cover}. For an $n\times n$ $0/1$ matrix $A$, the $\pm1$ matrix with first row and column all $1$ and the block $\mathbf1\mathbf1^{\mathsf T}-2A$ in the other entries has determinant $(-2)^n\det A$, which Hadamard's inequality bounds by $(n+1)^{(n+1)/2}$. So $\Dmax(N+1)\le(N+2)^{(N+2)/2}2^{-N-1}$, and with $\frac N2\log_2(1+\frac2N)\le1/\ln2$ this gives $\log_2\Dmax(N+1)\le\frac N2\log_2N+\log_2(N+2)+1/\ln2-N-1\le\frac N2\log_2N$ for $N\ge4$.
\end{proof}

With Theorem~\ref{thm:single}, $\log_2$ of the largest least scaling of a cover inequality on $N$ parties lies between $\frac N2\log_2N-(2+o(1))N$ and $\frac N2\log_2N$. Sums of cover inequalities on different sets of parties grow much faster (Theorem~\ref{thm:sums}).

\section{Integrally irreducible inequalities}\label{sec:irreducible}

Every cover inequality is a nonnegative rational combination of instances of $\MMI$ (Theorem~\ref{thm:cover}), and every instance of $\MMI$ has an integer map at $k=1$. A large least scaling could therefore come only from the fractions in such a combination: twice the two-triangle inequality $C_2$ of Example~\ref{ex:C2} is a sum of instances of $\MMI$, while $C_2$ itself needs $k=2$. Sums with integer coefficients behave differently, since the sum has an integer map at $k=1$ if the summands have one with both sides split (Lemma~\ref{lem:addition}). We therefore ask how large the least scaling can be for an inequality that is no sum of two others with integer coefficients (Definition~\ref{def:irreducible}). For example, $C_2=\Ir2+\MMI(A{:}B{:}C)+\MMI(D{:}E{:}F)$, and the scaling of $C_2$ sits in the summand $\Ir2$ of~\eqref{eq:R2}, which cannot be split further and has the spectrum $\{2,4,6,\dots\}$.

Theorem~\ref{thm:irred} shows that the growth of Theorem~\ref{thm:single} persists for an integrally irreducible summand of the inequality constructed there. Explicit examples and the implications for facets follow in Section~\ref{sec:irreducible-examples}.

\subsection{Tied terms and coins}\label{sec:irreducible-def}\label{sec:irreducible-tied}\label{sec:irreducible-star}

We identify an inequality with its coefficient vector $Q\in\R^{2^N-1}$, as after~\eqref{eq:Q}, and write $\Mon N$ for the set of valid inequalities on $N$ parties with integer coefficients. It is closed under addition, and so it is a monoid.

\begin{definition}[Integral irreducibility]\label{def:irreducible}
A valid inequality $Q\in\Mon N$, $Q\ne0$, is \emph{integrally irreducible} if $Q=Q_1+Q_2$ with $Q_1,Q_2\in\Mon N$ implies $Q_1=0$ or $Q_2=0$.
\end{definition}

In~\cite{Grimaldi:2026lbq} a holographic entropy inequality is called primitive if it cannot be written as a positive integer linear combination of other such inequalities, and the term is used for the facet inequalities. We say integrally irreducible for the first property and facet inequality for the second, so that the two can be told apart in what follows. In this section and in the appendices we say \emph{irreducible} for short. Every $Q\in\Mon N\setminus\{0\}$ is a finite sum of irreducible inequalities: $\HEC_N$ is a full-dimensional rational polyhedral cone~\cite{Bao:2015bfa,Avis:2021xnz}, so it contains an integer vector $h$ in its interior, and $Q\cdot h$ is then a positive integer for every nonzero $Q\in\Mon N$, since a nonzero linear form that is nonnegative on a full-dimensional cone is positive in its interior. In a splitting $Q=Q_1+Q_2$ into nonzero summands both numbers $Q_i\cdot h$ are smaller than $Q\cdot h$, so repeated splitting stops. A facet inequality, written as the integer vector whose coefficients have greatest common divisor $1$, is irreducible: if it is $Q_1+Q_2$, both summands vanish on the facet, which spans the hyperplane orthogonal to it, so both are nonnegative multiples of it, and integrality leaves only the multiples $0$ and $1$.

Let $y$ be a star of full support with total weight $Y$ (Definition~\ref{def:star}), and let $Q$ be valid and tight at $y$. If an LHS term $T$ of $Q$ were tied at $y$, the cut of $T$ at the bulk vertex of the star could be made cheaper without changing any other cut, and $Q$ would fail on the new graph. The cheaper cut comes from splitting the bulk vertex into two (Figure~\ref{fig:tied}). A related splitting of a vertex is used in~\cite{Lin_2026}.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.5pt},bulk/.style={circle,draw,thick,fill=white,inner sep=2.2pt},heavy/.style={line width=1.5pt},thin leg/.style={gray,line width=0.5pt}]
\coordinate (u1) at (4.7,2.3);
\coordinate (u2) at (4.7,-2.3);
\foreach \x in {0,1.1,2.2,3.3} {\draw[heavy] (\x,0)--(u1); \draw[thin leg] (\x,0)--(u2);}
\foreach \x in {6.1,7.2,8.3} {\draw[heavy] (\x,0)--(u2); \draw[thin leg] (\x,0)--(u1);}
\draw (u1)--(u2);
\draw[citeblue,very thick,dashed] plot[smooth,tension=0.55] coordinates {(-0.75,-0.2) (-0.3,-0.6) (1.6,-0.7) (3.3,-0.66) (4.15,-0.42) (4.7,0) (5.25,0.42) (6.1,0.66) (7.2,0.7) (8.6,0.6) (9.05,0.2)};
\foreach \l/\x in {A/0,B/1.1,C/2.2,D/3.3} {\node[pt] at (\x,0) {}; \node[left=2pt] at (\x,0) {$\l$};}
\foreach \l/\x in {E/6.1,F/7.2,\pur/8.3} {\node[pt] at (\x,0) {}; \node[right=2pt] at (\x,0) {$\l$};}
\node[bulk] at (u1) {}; \node[bulk] at (u2) {};
\node[above=3pt] at (u1) {$u_1$};
\node[below=3pt] at (u2) {$u_2$};
\node[left] at (1.6,1.4) {\small$\frac12y_a+\eta$};
\node[right] at (7.8,-1.4) {\small$\frac12y_a+\eta$};
\node[left] at (1.6,-1.4) {\small$\frac12y_a-\eta$};
\node[right] at (7.8,1.4) {\small$\frac12y_a-\eta$};
\node[left=1pt] at (4.7,0.6) {\small$\eta N$};
\node[right,citeblue] at (9.1,0.2) {\small$\frac Y2-\eta$};
\draw (-0.25,-2.75)--(3.55,-2.75) (5.85,-2.75)--(8.55,-2.75);
\node at (1.65,-3.05) {\small$T$};
\node at (7.2,-3.05) {\small$\V\setminus T$};
\end{tikzpicture}
\caption{The graph model in the proof of Lemma~\ref{lem:tied}, drawn for $N=6$ and the set $T=ABCD$, which is tied at the star of Figure~\ref{fig:forcing}. The bulk vertex of the star is split into $u_1$ and $u_2$, joined by an edge of weight $\eta N$, and each $a\in T$ has a leg of weight $\frac12y_a+\eta$ to $u_1$ (thick) and one of weight $\frac12y_a-\eta$ to $u_2$ (thin), while each $a\in\V\setminus T$ has the reverse. The dashed cut, which separates $T$ and $u_1$ from the rest, weighs $\frac Y2-\eta$, less than the entropy $\frac Y2$ of $T$ at the star.}\label{fig:tied}
\end{figure}

\begin{lemma}[Tied terms]\label{lem:tied}
Let $Q$ be valid, with real coefficients, and tight at a star $y$ with $y_a>0$ for all $a\in V$. If $T$ is tied at $y$, then $q_T\le0$. In particular no LHS term of $Q$ is tied at $y$.
\end{lemma}

\begin{proof}
Let $\chi_a=1$ for $a\in T$ and $\chi_a=-1$ for $a\in V\setminus T$, and let $0<\eta<\frac12\min_ay_a$. Let $g$ be the graph model with two bulk vertices $u_1,u_2$, an edge of weight $\frac12y_a+\eta\chi_a$ from the boundary vertex of $a$ to $u_1$ and one of weight $\frac12y_a-\eta\chi_a$ to $u_2$ for every $a\in V$, and an edge of weight $\eta N$ between $u_1$ and $u_2$. For $U\subseteq V$ let $\omega_a=1$ for $a\in U$ and $\omega_a=-1$ otherwise. A cut for $U$ that puts both bulk vertices on one side costs $y(U)$ or $Y-y(U)$, and one that puts $u_1$ on the side of $U$ and $u_2$ on the other side costs
\begin{equation*}
\sum_{a\notin U}\big(\tfrac12y_a+\eta\chi_a\big)+\sum_{a\in U}\big(\tfrac12y_a-\eta\chi_a\big)+\eta N=\tfrac Y2-\eta\chi\cdot\omega+\eta N\ ,
\end{equation*}
and $\frac Y2+\eta\chi\cdot\omega+\eta N$ with the two bulk vertices exchanged. If $U$ is not tied at $y$, then $\min(y(U),Y-y(U))<\frac Y2$, and for small $\eta$ the entropy of $U$ in $g$ is that of the star. If $U$ is tied, the entropy is $\min\big(\frac Y2,\frac Y2-\eta|\chi\cdot\omega|+\eta N\big)$. The vectors $\chi$ and $\omega$ have $N+1$ entries $\pm1$, so $\chi\cdot\omega=\pm(N+1)$ if $U$ is $T$ or $V\setminus T$, and $|\chi\cdot\omega|\le N-1$ otherwise. Hence $T$ has entropy $\frac Y2-\eta$ in $g$ and every other set has the entropy it has at the star. Validity and tightness give $0\le Q\cdot S(g)=Q\cdot S(y)-\eta q_T=-\eta q_T$.
\end{proof}

At a star where $Q$ is tight and no LHS term is tied, the one-point polytope (Definition~\ref{def:onepoint}) at a suitable word fixes every count except those of the tied RHS terms, and these satisfy one linear equation for each vertex of positive weight.

\begin{definition}[Star word, coins, coin polytope]\label{def:coin}
Let $Q$ be valid and tight at a star $y$, with no LHS term tied at $y$. The \emph{star word} $z_y\in\cube L$ has the bit $1$ exactly at the LHS terms that are heavy at $y$. The \emph{coins} of $Q$ at $y$ are its RHS terms that are tied at $y$, and $\beta_J$ is the coefficient of the coin $J$. For $a\in V$ put $v_J(a)=1-2[a\in J]$ and
\begin{equation}\label{eq:s7-by}
b_y(Q)_a=\sum_{T}q_T\Big([a\in T]+[T\text{ heavy at }y]\big(1-2[a\in T]\big)\Big)\ ,
\end{equation}
where $T$ runs over the nonempty subsets of $\parties$. The \emph{coin polytope} is
\begin{equation*}
\Pcoin y(Q)=\Big\{c\in\prod_{J\text{ coin}}[0,\beta_J]\colon\ \sum_{J\text{ coin}}c_Jv_J(a)=b_y(Q)_a\ \text{for every }a\in V\text{ with }y_a>0\Big\}\ .
\end{equation*}
\end{definition}

The vector $b_y(Q)$ is linear in $Q$. For $T\subseteq\parties$ the bracket gives $[\pur\in T]=0$, so the entry $b_y(Q)_\pur$ is the sum of the coefficients $q_T$ of the heavy terms.

\begin{lemma}[Star word]\label{lem:starword}
Let $Q$ and $y$ be as in Definition~\ref{def:coin}. Then $z_y\in\Real(Q)$, and every point of $\Pz{z_y}(Q)$ has the count $0$ at every light RHS term, the count $\beta_J$ at every heavy RHS term $J$, and coin counts that form a point of $\Pcoin y(Q)$. If $y_a>0$ for all $a\in V$, every point of this form lies in $\Pz{z_y}(Q)$. Hence $k\in\specA(Q)$ implies that $k\Pcoin y(Q)$ contains an integer point.
\end{lemma}

\begin{proof}
Two heavy sets $I,I'\subseteq\parties$ have $y(I)+y(I')>Y$, so they share a party, and a superset of a heavy set is heavy. So $z_y$ satisfies (R1) and (R2) of Definition~\ref{def:real}. Let $c\in\Pz{z_y}(Q)$, with $c_J\in[0,\beta_J]$ for every RHS term $J$. Multiply the row of $a\in V$ in~\eqref{eq:onepoint} by $y_a$ and add. On the left, the term $J$ contributes $c_Jy(V\setminus J)+(\beta_J-c_J)y(J)\ge\beta_JS_J(y)$. On the right, $\sum_ay_a\dal(z_y,\occx a)$ is the sum of $\alpha_ly(I_l)$ or $\alpha_ly(V\setminus I_l)$ over $l$, according as $I_l$ is light or heavy, which is $\sum_l\alpha_lS_{I_l}(y)$ because no LHS term is tied. So the left total is at least $\sum_J\beta_JS_J(y)$, the right total is $\sum_l\alpha_lS_{I_l}(y)$, these two numbers are equal because $Q$ is tight at $y$, and the rows give left total $\le$ right total. So every row with $y_a>0$ holds with equality, and every $J$ attains $\beta_JS_J(y)$, which means $c_J=0$ for light $J$ and $c_J=\beta_J$ for heavy $J$. With these values the row of $a$ reads, as an equality,
\begin{equation*}
\sum_{J\text{ coin}}c_J\big(1-2[a\in J]\big)=\sum_l\alpha_l\kappa_{I_l}(a)-\sum_J\beta_J\kappa_J(a)\ ,
\end{equation*}
with $\kappa_T(a)=[a\in T]$ for a light or tied term and $\kappa_T(a)=1-[a\in T]$ for a heavy one, and the right side is $b_y(Q)_a$ by~\eqref{eq:s7-by}. If all $y_a$ are positive, these equalities are all the rows, so every point of the stated form satisfies them. The last sentence follows from Lemma~\ref{lem:specincl} applied at $z_y\in\Real(Q)$.
\end{proof}

\subsection{Coin splitting and irreducible growth}\label{sec:irreducible-split}

Let $Q$ be tight at a star $y$ of full support, and let $Q=Q_1+\dots+Q_p$ with valid summands with integer coefficients. Every summand is tight at $y$, so by Lemma~\ref{lem:tied} the coefficient of each tied term of $Q$ is shared out among the summands, and the equations of the coin polytope add up over them. A coin of coefficient $1$ whose count is the same at every point of $\Pcoin y(Q)$ lies in exactly one summand and keeps that count there.

\begin{theorem}[Coin splitting]\label{thm:split}
Let $Q$ be a valid inequality with integer coefficients, tight at a star $y$ with $y_a>0$ for all $a\in V$, and let $Q=Q_1+\dots+Q_p$ with $Q_1,\dots,Q_p\in\Mon N$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $Q_t$ is tight at $y$ and has no LHS term tied at $y$. Every coin of $Q_t$ is a coin of $Q$, the coefficients of a coin $J$ in the $Q_t$ add up to its coefficient in $Q$, and $b_y(Q)=\sum_tb_y(Q_t)$.
\item If $c^{(t)}\in\Pcoin y(Q_t)$ for every $t$, extended by $0$ to the coins of $Q$ that are no coins of $Q_t$, then $\sum_tc^{(t)}\in\Pcoin y(Q)$.
\item If a coin $J_0$ of $Q$ has coefficient $1$ and $c_{J_0}=c^*$ at every point of $\Pcoin y(Q)$, then the summand $Q_t$ that contains $J_0$ has $\specA(Q_t)\subseteq\den(c^*)\Z$.
\end{enumerate}
Consequently, under the hypothesis of~\textup{(iii)}, some irreducible summand of $Q$ has $\specA\subseteq\den(c^*)\Z$, and it is superbalanced if $Q$ is.
\end{theorem}

\begin{proof}
(i) The numbers $Q_t\cdot S(y)$ are nonnegative and add up to $Q\cdot S(y)=0$, so all vanish, and Lemma~\ref{lem:tied} applies to every $Q_t$ and to $Q$. For a tied set $T$ the coefficients $q_T(Q_t)$ are therefore nonpositive integers with sum $q_T(Q)\le0$. If $T$ is no coin of $Q$, then $q_T(Q)=0$ and all $q_T(Q_t)$ vanish. If $T$ is a coin, the numbers $-q_T(Q_t)$ add up to its coefficient in $Q$. The vector $b_y$ is linear. (ii) The coordinates add up within the boxes by (i), and the equations add up by the linearity of $b_y$. (iii) The coin $J_0$ lies in exactly one summand $Q_t$ by (i). For $t'\ne t$ the polytope $\Pz{z}(Q_{t'})$ at the star word $z$ of $Q_{t'}$ is nonempty by Lemma~\ref{lem:oneword}, so $\Pcoin y(Q_{t'})$ contains a point $f^{(t')}$ by Lemma~\ref{lem:starword}. For $c\in\Pcoin y(Q_t)$ the point $c+\sum_{t'\ne t}f^{(t')}$ lies in $\Pcoin y(Q)$ by (ii), and its coordinate at $J_0$ is $c_{J_0}$, since $J_0$ is no coin of the other summands. So $c_{J_0}=c^*$ at every point of $\Pcoin y(Q_t)$, and Lemma~\ref{lem:starword} gives $kc^*\in\Z$ for every $k\in\specA(Q_t)$. For the last sentence, write $Q$ as a sum of irreducible inequalities (Section~\ref{sec:irreducible-def}) and apply (iii) to this sum. A summand of a superbalanced valid inequality is superbalanced, because the Bell values of valid inequalities are nonnegative and those of the summands add up to $0$.
\end{proof}

The cover inequalities of Section~\ref{sec:cover} with $\gamma_i>0$ for every party satisfy the hypotheses of Theorem~\ref{thm:split} at the star formed by the weights of their data, the star of Figure~\ref{fig:forcing}.

\begin{lemma}[The star of a cover inequality]\label{lem:tightstar}
Let $\Cov Er$ be the cover inequality of cover data with $\gamma_i>0$ for every party (Definition~\ref{def:cover}), and let $y$ be the star with $y_i=\gamma_i$ for $i\in\parties$ and $y_\pur=\gamma_\pur=\Gamma-2D$, of total weight $Y=2(\Gamma-D)$. Then $y$ has full support, $\Cov Er$ is tight at $y$, no LHS term is tied at $y$, the coins of $\Cov Er$ at $y$ are exactly the RHS terms $S(\parties\setminus E_b)$, and the star word $z_y$ is the word $\zhat$ of the proof of Theorem~\ref{thm:cover}.
\end{lemma}

\begin{proof}
The weight $y_\pur$ is positive by~\eqref{eq:H2}. Take $c\in\Pcov(E,r)$ in~\eqref{eq:identity}. All $\sigma_i$ vanish, and every remaining piece $\Tp W$ has $y(W)=Y/2$, since $y(\parties\setminus E_b)=\Gamma-D=y(E_b\cup\pur)$. Its pairs and single elements then weigh at most $Y/2$, so its value at $y$ is $\sum_{\{w,w'\}\subseteq W}(y_w+y_{w'})-(|W|-2)y(W)-y(W)=0$, and $\Cov Er\cdot S(y)=0$. The sets $\parties\setminus E_b$ are tied, and the single elements are light by~\eqref{eq:H3} and $\gamma_\pur<\Gamma-D$. A pair $ij$ with $a_{ij}>0$, see~\eqref{eq:s4-coeff}, lies in a piece $\Tp W$ with $|W|\ge3$, whose elements all have positive weight, so $y(ij)<y(W)=Y/2$, and it is light. An LHS term $\parties\setminus i$ has $r_i>0$, so $i$ lies in a block, and $\gamma_i<\gamma(E_b)=D$ because the block contains another party of positive weight. So $y(\parties\setminus i)=\Gamma-\gamma_i>Y/2$, and the heavy LHS terms are exactly those on which $\zhat$ has bit $1$.
\end{proof}

\begin{theorem}[Irreducible growth]\label{thm:irred}
For every large $N$ there is an integrally irreducible valid superbalanced inequality $Q$ on $N$ parties with $\specA(Q)\subseteq d\Z$ for an integer $d$ with
\begin{equation*}
\log_2d\ \ge\ \frac N2\log_2N-(2+o(1))N\ ,
\end{equation*}
so that $\kminA(Q)\ge N^{(1/2-o(1))N}$, and with $\kmin(Q)<\infty$. It is a summand of the inequality of Theorem~\ref{thm:single}.
\end{theorem}

\begin{proof}
Let $C=\Cov Er$ be the cover inequality of Theorem~\ref{thm:single} on $N$ parties. By Remark~\ref{rem:s6-block}, its data have $\beta_b=1$ for every block and $\gamma_i>0$ for every party, and the block $E_0$ has the same coordinate $c^*:=c_0$ at every point of $\Pcov(E,r)$, with $\log_2\den(c^*)\ge\frac N2\log_2N-(2+o(1))N$. By Lemma~\ref{lem:tightstar}, $C$ is tight at the star $y$ of its weights, which has full support, its coins are the terms $S(\parties\setminus E_b)$, all with coefficient $1$, and $z_y=\zhat$. By~\eqref{eq:s4-onepoint}, which holds for real points, the counts of these coins at every point of $\Pz{\zhat}(C)$ form a point of $\Pcov(E,r)$, with the count of $S(\parties\setminus E_b)$ as the coordinate $c_b$. By Lemma~\ref{lem:starword}, $\Pcoin y(C)\subseteq\Pcov(E,r)$, so the coin $\parties\setminus E_0$ has the count $c^*$ at all points of $\Pcoin y(C)$. Theorem~\ref{thm:split} gives an irreducible superbalanced summand $Q$ of $C$ with $\specA(Q)\subseteq\den(c^*)\Z$, and $\kmin(Q)<\infty$ by Theorem~\ref{thm:finite}.
\end{proof}

\begin{remark}\label{rem:s7-existence}
Theorem~\ref{thm:irred} is an existence statement. The cover inequality $C$ is explicit, the irreducible summand is not, and we do not know whether every party occurs in it. Beyond Theorem~\ref{thm:single}, which rests on a proposition of Alon and V\~u~\cite{Alon_1997}, the lower bound uses Lemma~\ref{lem:oneword}, and Theorem~\ref{thm:finite} enters only through $\kmin(Q)<\infty$.
\end{remark}

\subsection{Explicit examples and facets}\label{sec:irreducible-examples}\label{sec:irreducible-facets}

Explicit irreducible inequalities can be certified one by one. We give three, $\Ir2$, $\Ir3$ and $\Ir4$, where $\Ir d$ has the spectrum $\{d,2d,3d,\dots\}$. Their coins are listed in Table~\ref{tab:spectra}. On six parties, with a term $S(I)$ written as $I$ as in Example~\ref{ex:C2},
\begin{equation}\label{eq:R2}
\begin{split}
\Ir2:\quad&\big(AB+AC+AD+AE+AF+BC+BD+BE\\
&\quad+BF+CD+CE+CF+DE+DF+EF\big)+ABC+DEF\\
&\quad+\big(ABCDE+ABCDF+ABCEF+ABDEF+ACDEF+BCDEF\big)\\
&\qquad\ge\ 4\big(A+B+C+D+E+F\big)+ABCD+ABCE+ABCF\\
&\qquad\quad+ADEF+BDEF+CDEF+3ABCDEF\ ,
\end{split}
\end{equation}
which is the inequality $U_6$ of~\cite{Hippelainen:2026paper1} (a name unrelated to the pieces $\Up i$). The second is on seven parties and is what remains of the hexagon inequality $C_3$ of Example~\ref{ex:C3} when three instances of $\MMI$ are taken out, $\Ir3=C_3-\MMI(A{:}D{:}G)-\MMI(B{:}E{:}G)-\MMI(C{:}F{:}G)$. The third is also on seven parties. Both are printed in Appendix~\ref{app:printed}.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{|l|c|l|l|}
\hline\hline
$Q$ & $y_\pur$ & coins & point $c$\\
\hline
$\Ir2$ & $2$ & $ABCD,ABCE,ABCF,ADEF,BDEF,CDEF$ & $\frac12(1,1,1,1,1,1)$\\
$\Ir3$ & $1$ & $CEFG,ADFG,ABEG,BCFG,ACDG,BDEG$ & $\frac13(1,1,1,1,1,1)$\\
$\Ir4$ & $1$ & $ABDF,ABCF,BEFG,ABCE,AEFG,CDEF,BCDG$ & $\frac14(1,2,1,3,2,2,1)$\\
\hline\hline
\end{tabular}
\caption{The stars that force the spectra of Proposition~\ref{prop:spectra}. Every party has weight $1$ and the purifier has the weight $y_\pur$. The coin polytope $\Pcoin y(Q)$ is the single point $c$, whose coordinates are listed in the order of the coins.}\label{tab:spectra}
\end{table}

\begin{proposition}[Spectra]\label{prop:spectra}
The inequalities $\Ir2$, $\Ir3$ and $\Ir4$ are valid, superbalanced and integrally irreducible, and $\spec(\Ir d)=\specA(\Ir d)=\{d,2d,3d,\dots\}$ for $d=2,3,4$.
\end{proposition}

\begin{proof}
Lower side: at the star $y$ of Table~\ref{tab:spectra} each $\Ir d$ is tight, has no tied LHS term and has coins with coefficient $1$, and the equations of $\Pcoin y(\Ir d)$ have the unique solution $c$ of the table, whose least common denominator is $d$ (exact computation, Appendix~\ref{app:comp}). Lemma~\ref{lem:starword} gives $\specA(\Ir d)\subseteq d\Z$. Upper side: $d\Ir d$ is a sum, with nonnegative integer coefficients, of $20$, $45$ and $68$ instances of $\MMI$, counted with multiplicity, for $d=2,3,4$. Every instance of $\MMI$ has an integer map at $k=1$ with both sides split (Appendix~\ref{app:irred}), so Lemma~\ref{lem:addition} gives $d\in\spec(\Ir d)$, and $\spec(\Ir d)$ contains every multiple of $d$. The same sums prove validity, and superbalance is a finite check of Bell values. Irreducibility rests on the certificates described below.
\end{proof}

On the full cube, $\kmin(\Ir2)=2$ is a case that~\cite{Hippelainen:2026paper1} left undecided, where $\kminA=2$ was shown. It is also settled in Corollary~4.1 of~\cite{Zenodo_24752793} and in~\cite{Martin_2026}.

Irreducibility is a statement about all splittings, and we prove it by certificates that a computer checks. If $Q=Q_1+Q_2$ with valid integer summands, both summands vanish on every graph model at which $Q$ vanishes, and on any other graph model with integer weights each takes an integer value between $0$ and the value of $Q$. A certificate lists such graph models and integer linear relations among their entropy vectors. Starting from a graph model at which $Q$ has the value $1$, where one summand must vanish, the relations force this summand to vanish on further graph models until it is determined and equal to $0$ (Lemma~\ref{lem:cert}). The certificates of $\Ir2$, $\Ir3$ and $\Ir4$ are checked in exact integer arithmetic (Appendix~\ref{app:comp}).

The inequalities $\Ir2$, $\Ir3$ and $\Ir4$ define no facets (Remark~\ref{rem:intsums}). For the facets themselves the coin polytope gives a dichotomy: an inequality with a forced fraction is either built from facets that need a scaling themselves, or it needs that fraction as a common denominator when it is written through facets.

\begin{proposition}[Facet dichotomy]\label{prop:dichotomy}
Let $C$ be a valid inequality with integer coefficients, tight at a star $y$ with $y_a>0$ for all $a\in V$, with a coin $J_0$ whose count is $c^*$ at every point of $\Pcoin y(C)$. Let $D_0C=\sum_in_iF_i$ with integers $D_0\ge1$ and $n_i\ge1$ and valid inequalities $F_i$ with integer coefficients, for instance facet inequalities. Then some $\Pcoin y(F_i)$ contains no integer point, so that $\kminA(F_i)>1$, or $\den(c^*)$ divides $D_0$.
\end{proposition}

\begin{proof}
Apply Theorem~\ref{thm:split}\textup{(i)} to $D_0C=\sum_in_iF_i$, with $F_i$ repeated $n_i$ times: every $F_i$ is tight at $y$ and has no tied LHS term, its coins are coins of $C$, $\sum_in_ib_y(F_i)=D_0b_y(C)$, and the coefficients $n_i\beta_J(F_i)$ of a coin $J$ add up to $D_0\beta_J(C)$. If every $\Pcoin y(F_i)$ contains an integer point $f^{(i)}$, then $\frac1{D_0}\sum_in_if^{(i)}$ lies in $\Pcoin y(C)$, so its coordinate at $J_0$ is $c^*$, and $D_0c^*=\sum_in_if^{(i)}_{J_0}$ is an integer. If some $\Pcoin y(F_i)$ has no integer point, Lemma~\ref{lem:starword} gives $1\notin\specA(F_i)$.
\end{proof}

Every valid $C$ is a nonnegative rational combination of facet inequalities, so a writing $D_0C=\sum_in_iF_i$ with facets $F_i$ always exists. For the inequality of Theorem~\ref{thm:single}, Proposition~\ref{prop:dichotomy} says that either some facet of $\HEC_N$ that is tight at the star has $\kminA>1$, or every such writing has $D_0$ divisible by $\den(c^*)$, which is at least $N^{(1/2-o(1))N}$. The same holds for the cover inequalities of Table~\ref{tab:dN} in Appendix~\ref{sec:irreducible-table}, with their forced denominators $d_N$ in place of $\den(c^*)$. For writings through instances of $\MMI$ in place of facets the denominator $2$ occurs: $2\Ir2$ is a sum of $20$ instances of $\MMI$, and $\Ir2$ itself is no such sum with integer coefficients.

\begin{remark}\label{rem:intsums}
None of $\Ir2$, $\Ir3$ and $\Ir4$ is a sum, with nonnegative integer coefficients, of facet inequalities, written as integer vectors with coefficients of greatest common divisor $1$, and of instances of $S(K)\ge0$ with $K\subseteq\parties$. In such a sum irreducibility would leave a single summand with coefficient $1$. It is no $S(K)$, since $\Ir d$ is balanced, and it is no facet inequality: a facet inequality is a combination with positive coefficients only of its own multiples, while $\Ir d$ is one of two or more instances of $\MMI$ that are not multiples of each other (Appendix~\ref{app:comp}). So $\Ir2$ for $N=6$, and $\Ir3$ and $\Ir4$ for $N=7$, belong to the Hilbert basis of $\Mon N$, see e.g.~\cite{Bruns_2010}, in addition to the facet inequalities. For the inequalities valid on submodular functions the same phenomenon was found in~\cite[Theorem~4.1]{Hemmecke_2008}.
\end{remark}

\section{Sums on shared parties}\label{sec:sums}

When cover inequalities on different sets of parties are added, each summand keeps its own forced word $\zhat$ of Theorem~\ref{thm:cover}, provided every set of parties has enough weight outside each of the others. So the spectrum of the sum is the intersection of the spectra of the summands, and coprime denominators multiply. Disjoint sums have the same property~\cite{Hippelainen:2026paper2}, but there every cover inequality needs at least five parties of its own. Summands that share most of their parties can be exponentially many, and this makes $\log_2\kmin$ exponential in $N$ (Theorem~\ref{thm:sums}).

\subsection{The overlap theorem}\label{sec:sums-overlap}

Let $P_1,\dots,P_M\subseteq\parties$, and for each $a$ let $(E^a,\beta^a,r^a,s^a,\gamma^a)$ be cover data on the set of parties $P_a$, that is, as in Definition~\ref{def:cover} with $\parties$ replaced by $P_a$ and $N$ by $|P_a|$, with the common purifier $\pur$. Write $D_a$ and $\Gamma_a$ for the block weight and the total weight, $\Pcov_a=\Pcov(E^a,r^a)$, $C_a=\Cov{E^a}{r^a}$, and $\mu^a_i$, $\mu^a_\pur$ for the coefficients~\eqref{eq:s4-coeff}. The summand index $a$ is a superscript on the cover data and on $\mu^a$, and a subscript on $P_a$ and on the objects derived from the data. The terms of $C_a$ are the sets $P_a\setminus i$, the pairs in $P_a$, the sets $P_a\setminus E^a_b$, the single parties of $P_a$ and $P_a$ itself, and we read $C_a$ as an inequality on $\parties$ in which the parties outside $P_a$ lie in no term.

\begin{theorem}[Overlap]\label{thm:overlap}
If
\begin{equation}\label{eq:s8-hyp}
\gamma^a(P_a\setminus P_{a'})\ >\ D_a\qquad\text{for all }a\ne a'\ ,
\end{equation}
then $Q=C_1+\cdots+C_M$ has integer coefficients, is valid and superbalanced, no set is an LHS term of one summand and an RHS term of another, and
\begin{equation*}
\spec(Q)=\specA(Q)=\bigcap_{a=1}^M\spec(\Pcov_a)\ .
\end{equation*}
If some bound $\beta^a_b$ equals $1$, the coefficients of $Q$ have greatest common divisor $1$.
\end{theorem}

A party $h\in P_a$ that lies in no block of $E^a$ and has $r^a_h=0$ is \emph{private}. If the other parties of $P_a$ weigh more than $D_a$, the data remain cover data when $h$ is given any weight above $D_a$, and $\Pcov_a$ and $C_a$ do not change. Private parties of this kind make~\eqref{eq:s8-hyp} easy to satisfy.

The proof runs the proof of Theorem~\ref{thm:cover} for each summand at its own word $\zhat_a$, and the hypothesis~\eqref{eq:s8-hyp} ensures that no term lies on both sides of $Q$, that the word $\zhat_a$ is realizable for the whole sum, and that at $\zhat_a$ the RHS terms of the other summands are forced to the count $0$. The first two hold because no large term of $C_a$ fits into another $P_{a'}$, the third because every set inside another $P_{a'}$ is light at the star of $C_a$, the star with legs $\gamma^a_i$ of that proof.

\begin{proof}
\emph{Large terms.} Call the terms of $C_a$ with at least three elements large. They are $P_a\setminus i$ with $r^a_i>0$, $P_a\setminus E^a_b$ and $P_a$, as $|P_a|\ge5$ and $|E^a_b|\le|P_a|-3$. If $r^a_i>0$, then $\gamma^a_i\le D_a$, since either $\gamma^a_i=0$ or the coverage of $i$ at a point of $\Pcov_a$ is $r^a_i>0$, so that $i$ lies in a block. If a large term $T$ of $C_a$ were contained in $P_{a'}$, $a'\ne a$, then $P_a\setminus P_{a'}\subseteq P_a\setminus T$, which is such a party $i$, a block or empty, and $\gamma^a(P_a\setminus P_{a'})\le D_a$ would contradict~\eqref{eq:s8-hyp}. Hence
\begin{equation}\label{eq:s8-large}
\text{no large term of }C_a\text{ is contained in }P_{a'}\quad\text{for }a'\ne a\ .
\end{equation}

\emph{Terms of the sum.} A term common to $C_a$ and $C_{a'}$, $a\ne a'$, lies in $P_a\cap P_{a'}$, so by~\eqref{eq:s8-large} it is a pair, an LHS term of both, or a single party, an RHS term of both. Within one summand no term lies on both sides (proof of Theorem~\ref{thm:cover}). So no term of $Q$ does, the coefficients of $Q$ are the sums of those of the summands, and the large terms of $C_a$ occur in no other summand. In particular $S(P_a\setminus E^a_b)$ has the coefficient $\beta^a_b$ in $Q$, which gives the statement on the greatest common divisor. Each $C_a$ is valid and superbalanced (Theorem~\ref{thm:cover}), also on $\parties$, since adding parties that lie in no term preserves both~\cite{Avis:2021xnz,Hippelainen:2026paper2}, and so is $Q$.

\emph{The word.} Let $\zhat_a$ have bit $1$ exactly on the terms $S(P_a\setminus i)$ with $r^a_i>0$. Two of these sets meet. An LHS term of $Q$ that contains $P_a\setminus i$ is large, and it is a term of $C_a$, since otherwise $P_a\setminus i$ would lie in some $P_{a'}$, against~\eqref{eq:s8-large}, so it is $P_a\setminus i$ itself. Hence $\zhat_a$ satisfies (R1) and (R2) and lies in $\Real(Q)$ (Definition~\ref{def:real}).

\emph{The rows.} Let $n$ be an integer map for $kQ$ on $\Real(Q)$ or on the full cube. By Lemma~\ref{lem:specincl}, $n(\zhat_a)/k\in\Pz{\zhat_a}(Q)$, and we use the rows of the elements $h$ of $\V_a=P_a\cup\{\pur\}$ only. The pin of $h$ gives a subset of $P_a$ the same bit or count whether it is read in $P_a$ or in $\parties$, so the terms of $C_a$ enter these rows as in the proof of Theorem~\ref{thm:cover}, with the coordinates $c_b$, $t_j$ for $j\in P_a$, where the range of $t_j$ is now the coefficient of $S(j)$ in $Q$, and $t_\pur$, which is $\mu^a_\pur$ minus the count of $S(P_a)$. Every other RHS term $J$ of $Q$ is a term of some $C_{a'}$, $a'\ne a$, so $J\subseteq P_{a'}$, and we write $w_J$ for its count divided by $k$. Let $\deg_{a'}(h)$ be the total coefficient of the LHS terms of $C_{a'}$ that contain $h$. The word $\zhat_a$ has bit $0$ on every LHS term of $C_{a'}$, $a'\ne a$, and $\occx h$ has bit $1$ on those that contain $h$, so $\dal(\zhat_a,\occx h)$ exceeds~\eqref{eq:s4-dist} by $\sum_{a'\ne a}\deg_{a'}(h)$. On the right, $J$ contributes $w_J(1-2[h\in J])+\beta_J[h\in J]$, and the part of the coefficient of $S(h)$ that comes from the other summands contributes a constant. All these constants add up to the total RHS coefficient of the terms of the $C_{a'}$ that contain $h$, which is $\sum_{a'\ne a}\deg_{a'}(h)$ because each $C_{a'}$ is balanced. So the constants cancel, and in the notation of~\eqref{eq:rows} the rows are
\begin{equation}\label{eq:s8-rows}
\begin{split}
&2\big(c(h)-r^a_h\big)-\big(|c|-s^a\big)+|t|-2t_h+\sum_Jw_J\big(1-2[h\in J]\big)\ \le\ 0\quad(h\in P_a)\ ,\\
&\big(|c|-s^a\big)+|t|-2t_\pur+\sum_Jw_J\ \le\ 0\ .
\end{split}
\end{equation}

\emph{The weighted sum.} Give the row of $h\in P_a$ the weight $\gamma^a_h$ and that of $\pur$ the weight $\Gamma_a-2D_a$, of total $Y_a=2(\Gamma_a-D_a)$. As in the proof of Theorem~\ref{thm:cover}, the block counts and the constants cancel, and the single counts $t_h$ receive the positive factors $Y_a-2\gamma^a_h$. The count $w_J$ receives $Y_a-2\gamma^a(J\cap P_a)$, which is positive, since $J\subseteq P_{a'}$ for some $a'\ne a$ and by~\eqref{eq:s8-hyp}
\begin{equation*}
\gamma^a(J\cap P_a)\ \le\ \gamma^a(P_a\cap P_{a'})\ =\ \Gamma_a-\gamma^a(P_a\setminus P_{a'})\ <\ \Gamma_a-D_a\ =\ \frac{Y_a}2\ .
\end{equation*}
All $t_h$ and $w_J$ therefore vanish. Then~\eqref{eq:s8-rows} are the rows~\eqref{eq:rows} of $C_a$ with $t=0$, the end of the proof of Theorem~\ref{thm:cover} gives $c\in\Pcov_a$, and $kc$ is integral. So $\specA(Q)\subseteq\spec(\Pcov_a)$ for every $a$.

\emph{The maps.} Let $k\in\bigcap_a\spec(\Pcov_a)$ and let $n^a$ be the integer map for $kC_a$ on the full cube of $C_a$ from the proof of Theorem~\ref{thm:cover}. Put $n(x)=\sum_an^a(x|_a)$, where $x|_a$ is the restriction of the word $x$ to the LHS terms of $C_a$, a common pair being one bit read by every summand that contains it, and the count of an RHS term is the sum of the counts that the summands give it. A party outside $P_a$ has the occurrence word $0$ in $C_a$, so the pins of the $n^a$ add up to the pins of $Q$, and the ranges add up to those of $kQ$, since no RHS term of one summand is an LHS term of another. Flipping the bit of an LHS term $T$ changes the counts of $n^a$ by at most $k$ times the coefficient of $T$ in $C_a$ in total, and these coefficients add up to that of $T$ in $Q$. The contraction condition on the edges of the cube suffices~\cite{Bao:2015bfa,Hippelainen:2026paper2}, so $n$ is an integer map for $kQ$ on the full cube, and $\bigcap_a\spec(\Pcov_a)\subseteq\spec(Q)\subseteq\specA(Q)$.
\end{proof}

For example, the two inequalities of Section~\ref{sec:cover-examples} can be added on the same six parties $A,\dots,F$, each with a private party of its own. The sum is an inequality on eight parties whose spectra are $\{2,4,6,\dots\}\cap\{3,6,9,\dots\}=\{6,12,18,\dots\}$. With ten summands the least scaling exceeds $N^N$ already at $N=16$, while a single cover inequality has least scaling at most $N^{N/2}$ (Proposition~\ref{prop:singlecap}). Both sums are given in Appendix~\ref{sec:sums-instances}.

\subsection{Doubly exponential growth}\label{sec:sums-growth}

To make $\log_2\kmin$ exponential in $N$, Theorem~\ref{thm:overlap} needs exponentially many sets of parties that pairwise satisfy~\eqref{eq:s8-hyp}, and on each of them cover data whose polytope is a point with its own prime denominator. Sets of $p$ parties that pairwise differ in at least six parties give the first. For the second we describe cover data by a block system: a finite set whose elements are the blocks, and a family of subsets, the parties. A block $b$ stands for the set $E_b$ of the parties that contain it, and the coverage of a party $i$ is $c(i)=\sum_{b\in i}c_b$. In the block systems below, the \emph{lists}, the parties are the parts of five partitions of the set of blocks, so every block lies in exactly five parties, and the blocks carry integer slopes
\begin{equation}\label{eq:s8-slopes}
e_1=1\ ,\quad e_2=-1\ ,\quad e_3=1\ ,\qquad e_i=-\big(e_{i-1}+e_{i-3}\big)\quad(i\ge4)\ .
\end{equation}
By induction $e_i$ has the sign $(-1)^{i+1}$ and $|e_i|=|e_{i-1}|+|e_{i-3}|$, which gives $1,1,1,2,3,4,6,9,13,19,\dots$, growing like $\lambda^i$, where $\lambda=1.46557\ldots$ is the real root of $\lambda^3=\lambda^2+1$. For large $\ell$ most parties of a list contain three blocks whose slopes add up to $0$. Along these parties the coverage equations determine every coordinate from the first one, with the slope as the factor, and one further party, whose slopes add up to $q$, fixes the first coordinate at $1/q$.

\begin{lemma}[Lists with a prescribed denominator]\label{lem:lists}
Let $\ell\ge7$ be odd and let $q$ be an integer with $e_\ell<q\le\sum_{i\le\ell,e_i>0}e_i$. There are cover data on $p=\ell+5$ parties, with $\ell+1$ blocks of five parties each, all bounds and all weights equal to $1$ and every party in some block, whose cover polytope is a single point $c$ with $c_1=1/q$ and $qc$ integral. Its spectrum is $\{q,2q,3q,\dots\}$.
\end{lemma}

\begin{proof}
The blocks are $b_1,\dots,b_\ell$, with the slopes $e_1,\dots,e_\ell$, and $b_*$, with $e_*=-\sum_{i\le\ell}e_i$. For $4\le i\le\ell$ the \emph{window} $W_i=\{b_{i-3},b_{i-1},b_i\}$ consists of three blocks among four consecutive indices, and its slopes add up to $0$. For $j=0,1,2,3$ the partition number $j$ consists of the windows $W_i$ with $i\equiv j\pmod4$, which are disjoint, of the pair $\{b_1,b_2\}$ if $j=2$ and $\{b_2,b_3\}$ if $j=3$, which lie below the first window $W_6$ or $W_7$ of their partition, and of a remainder that contains all other blocks. The fifth partition is $F$ and its complement, where $F\subseteq\{b_1,\dots,b_\ell\}$ has slopes adding up to $q$. Such an $F$ exists: since $|e_i|\le1+\sum_{i'<i}|e_{i'}|$, the sums of the $|e_i|$ over sets $G$ of indices take every integer value from $0$ to $\sum_i|e_i|$, and $\sum_{i\in G}e_i=\sum_{i\in G\triangle G_-}|e_i|-\sum_{i\in G_-}|e_i|$, with $G_-$ the indices of negative slope, so the sums of the $e_i$ over sets of indices cover all integers from $\sum_{e_i<0}e_i$ to $\sum_{e_i>0}e_i$. The remainders and the complement of $F$ contain $b_*$, so all parts are nonempty, and there are $(\ell-3)+2+4+2=p$ of them.

The slopes add up to $0$ on the windows, the pairs and the whole set, hence on the remainders, to $q$ on $F$ and to $-q$ on its complement. Put $c_b=(e_b\bmod q)/q\in[0,1)$. As $c_b-e_b/q$ is an integer, the coverages are integers, which we take as the demands $r_i$, and so is $s=\sum_bc_b$, the total. With bounds and weights $1$,~\eqref{eq:H1}--\eqref{eq:H4} hold with $D=5$ and $\Gamma=p\ge12$, the size bounds hold, and $c\in\Pcov(E,r)$. Let $c'$ be any real solution of $\sum_bc'_b=s$ and $c'(i)=r_i$, and write $c'_i=c'_{b_i}$. The equations of the two pairs give $c'_2$ and $c'_3$, and that of $W_i$ gives $c'_i$, as an integer minus earlier coordinates, so by~\eqref{eq:s8-slopes} and induction $c'_b=e_bc'_1+n_b$ with integers $n_b$ fixed by the demands, for every $b$, the total giving it for $b_*$. The equation of $F$ then reads $qc'_1+\sum_{b\in F}n_b=r_F$ and fixes $c'_1$. So the solution is unique, $\Pcov(E,r)=\{c\}$, and two blocks in the same five parties are impossible, as moving weight between them would give another solution. Finally $c_1=1/q$ and $c\in\frac1q\Z^{\ell+1}$, so $kc$ is integral exactly when $q$ divides $k$. Of the bound $e_\ell<q$ the proof uses only $q\ge2$, which gives $c_1=1/q$.
\end{proof}

\begin{table}[!htbp]
\centering\small
\begin{tabular}{|l|l|}
\hline\hline
partition & parties, with their demands $r_i$\\
\hline
$j=0$ & $W_4=\{b_1,b_3,b_4\}$, $1$;\quad $\{b_2,b_5,b_6,b_7,b_*\}$, $3$\\
$j=1$ & $W_5=\{b_2,b_4,b_5\}$, $2$;\quad $\{b_1,b_3,b_6,b_7,b_*\}$, $2$\\
$j=2$ & $W_6=\{b_3,b_5,b_6\}$, $1$;\quad $\{b_1,b_2\}$, $1$;\quad $\{b_4,b_7,b_*\}$, $2$\\
$j=3$ & $W_7=\{b_4,b_6,b_7\}$, $2$;\quad $\{b_2,b_3\}$, $1$;\quad $\{b_1,b_5,b_*\}$, $1$\\
fifth & $F=\{b_1,b_3,b_5,b_7\}$, $1$;\quad $\{b_2,b_4,b_6,b_*\}$, $3$\\
\hline\hline
\end{tabular}
\caption{The list of Lemma~\ref{lem:lists} for $\ell=7$ and $q=11$, on $p=12$ parties. The slopes of $b_1,\dots,b_7,b_*$ are $1,-1,1,-2,3,-4,6,-4$, and the single point of the cover polytope is $c=\frac1{11}(1,10,1,9,3,7,6,7)$, with total $s=4$. The slopes add up to $11$ on $F$, to $-11$ on its complement and to $0$ on every other party.}\label{tab:list11}
\end{table}

Table~\ref{tab:list11} shows the list for $\ell=7$ and $q=11$, where $e_7=6<11\le1+1+3+6$. Its cover inequality has least scaling $11$ on twelve parties. With $H_2(\xi)=-\xi\log_2\xi-(1-\xi)\log_2(1-\xi)$ the binary entropy, which decreases from $1$ to $0$ on $\frac12<\xi<1$ while $\xi\log_2\lambda$ increases, put
\begin{equation}\label{eq:s8-theta}
\theta_*=\max_{\frac12<\xi<1}\min\big(H_2(\xi),\xi\log_2\lambda\big)=H_2(\xi_*)=0.4922\ldots\ ,
\end{equation}
where $\xi_*=0.8925\ldots$ is the point at which $H_2(\xi_*)=\xi_*\log_2\lambda$, and $\log_2\lambda=0.5514\ldots$.

\begin{theorem}[Growth of sums]\label{thm:sums}
For every $\theta<\theta_*$ and every large $N$ there is a valid superbalanced inequality $Q$ on $N$ parties, with integer coefficients of greatest common divisor $1$ and every party in some term, such that
\begin{equation*}
\kmin(Q)=\kminA(Q)<\infty\ ,\qquad\log_2\kmin(Q)\ \ge\ 2^{\theta N}\ .
\end{equation*}
\end{theorem}

\begin{proof}
Let $p$ be the even one of $\lfloor\xi_*N\rfloor$ and $\lfloor\xi_*N\rfloor-1$, and $\ell=p-5$. For large $N$, $\ell\ge7$, $2p\ge N$ and $N-p\ge6$.

\emph{Party sets.} The sets $P_1=\{1,\dots,p\}$ and $P_2=\{N-p+1,\dots,N\}$ cover $\parties$ and $|P_1\setminus P_2|=N-p\ge6$. Add sets of $p$ parties one at a time as long as one differs from every chosen set in at least six parties, $|P_a\setminus P_{a'}|\ge6$. A chosen set excludes at most $\sum_{j\le5}\binom pj\binom{N-p}j\le6N^{10}$ sets, so $M_0\ge\binom Np/(6N^{10})$ sets are chosen. The term $\binom Np2^{-NH_2(p/N)}$ is the largest of the $N+1$ terms of the binomial expansion of $\big(\frac pN+1-\frac pN\big)^N=1$, so $\binom Np\ge2^{NH_2(p/N)}/(N+1)$, and as $NH_2(p/N)=NH_2(\xi_*)-O(1)$, $\log_2M_0\ge\theta_*N-O(\log N)$.

\emph{Primes.} By induction from $\lambda^{i-3}=\lambda^{i-4}+\lambda^{i-6}$, $|e_i|\ge\lambda^{i-3}$, and $e_\ell\le2|e_{\ell-1}|\le4e_{\ell-2}$, as the $|e_i|$ do not decrease. So the range of Lemma~\ref{lem:lists} contains $\big(e_\ell,\frac54e_\ell\big]$, which by the prime number theorem, see e.g.~\cite{Montgomery_2006}, contains at least $\kappa e_\ell/\ln e_\ell$ primes for a constant $\kappa>0$ and large $e_\ell$. With $\lambda^{\ell-3}\le e_\ell\le2^\ell$ their number $M_1$ has $\log_2M_1\ge\ell\log_2\lambda-O(\log N)=\theta_*N-O(\log N)$, since $\xi_*\log_2\lambda=H_2(\xi_*)$.

\emph{The sum.} Let $M=\min(M_0,M_1)$, take $P_1$, $P_2$ and $M-2$ further chosen sets, give them distinct primes $q_1,\dots,q_M$ of the range, and put on $P_a$ the list of Lemma~\ref{lem:lists} for $\ell$ and $q_a$, its parties identified with the elements of $P_a$ in any order. All weights are $1$ and $D_a=5$, so~\eqref{eq:s8-hyp} is $|P_a\setminus P_{a'}|\ge6$. By Theorem~\ref{thm:overlap} the sum $Q$ of the $M$ cover inequalities is valid and superbalanced, with integer coefficients of greatest common divisor $1$, and
\begin{equation*}
\spec(Q)=\specA(Q)=\bigcap_{a=1}^M\{q_a,2q_a,\dots\}=\{K,2K,\dots\}\ ,\qquad K=q_1q_2\cdots q_M\ .
\end{equation*}
Every party lies in $P_1$ or $P_2$, say in $P_a$, and there outside some block $E^a_{b'}$, as every partition of a list has at least two parts, so it lies in the term $S(P_a\setminus E^a_{b'})$, of coefficient $1$ in $Q$. Finally $\log_2\kmin(Q)=\log_2K\ge M\ge2^{\theta_*N-O(\log N)}\ge2^{\theta N}$ for large $N$.
\end{proof}

The growth of Theorem~\ref{thm:sums} is a statement about sums: each summand has a prime least scaling below $2^N$, and the size of $\kmin(Q)$ comes from their number. The coin splitting of Section~\ref{sec:irreducible} needs a star of full support (Theorem~\ref{thm:split}), and the stars that force the denominators here give the parties outside $P_a$ the weight $0$, so that theorem does not apply to them.

\section{Conclusions}\label{sec:conclusions}

We have identified a mechanism that fixes the scaling needed by contraction proofs of a class of inequalities. For the cover inequality of a system of blocks, the contraction conditions at one bulk piece were shown to force every map to carry a $k$-fold exact cover of the blocks, so that $k$ times the inequality has an integer map exactly when such a cover exists (Theorem~\ref{thm:cover}). Deciding whether the least scaling of a cover inequality is $1$ was shown to be NP-hard (Section~\ref{sec:hard}). A least scaling of at least $N^{(1/2-o(1))N}$ was obtained for a single cover inequality on $N$ parties, which agrees with the bound $N^{N/2}$ for every cover inequality up to the $o(1)$ in the exponent (Section~\ref{sec:single}), and for an integrally irreducible inequality (Section~\ref{sec:irreducible}). Some sums of cover inequalities on overlapping sets of parties have $\log_2\kmin\ge2^{\theta N}$ for every $\theta<\theta_*$ and large $N$ (Section~\ref{sec:sums}).

A proof shares out the bulk pieces among the RHS regions in fractions. The least scaling is the common denominator that these fractions need, and for a cover inequality it is decided at a single bulk piece.

For holographic states the results give no further constraint, since all inequalities of this paper follow from the facet inequalities of the cone. What grows is the scaling of a certificate of validity. Proposition~\ref{prop:dichotomy} leaves two possibilities for the inequality $C$ of Theorem~\ref{thm:single}: some facet that is tight at the star of $C$ has a least scaling above $1$ on the realizable domain, or every writing of a multiple $D_0C$ as a sum of facet inequalities with positive integer coefficients has $D_0$ divisible by the forced denominator. We do not know which of the two holds, or whether both do.

Multiple lines of generalization lie open. First, how large the least scaling of a facet of $\HEC_N$ can be. Whether some facet has a least scaling above $1$ was left undecided in~\cite{Hippelainen:2026paper1,Hippelainen:2026paper2}, and one with $\kminA=2$ is given for every $N\ge8$ in~\cite{Thirumal_2026}. We know of none with a larger $\kminA$, and of none with a least scaling above $1$ for $N\le7$. Second, an explicit family of integrally irreducible inequalities with unbounded least scaling. Theorem~\ref{thm:irred} gives existence, and the explicit examples of this paper stop at the least scaling $4$. Third, whether a single integrally irreducible inequality can have a least scaling that grows doubly exponentially with $N$ (Section~\ref{sec:sums-growth}). Fourth, the true growth of the least scaling. We do not determine how large the least scaling of a valid superbalanced inequality on $N$ parties with integer coefficients of greatest common divisor $1$ can be: the constant $\theta_*$ is the bound of one construction, we prove no upper bound for sums of cover inequalities, and for a general valid inequality with integer coefficients, the bound of~\cite[Corollary~6.3]{Zenodo_24752793} is doubly exponential in the number $L$ of LHS terms. We relegate such questions to future work.

\appendix
\section{Proofs for Section~\ref{sec:cover}}\label{app:cover}

This appendix gives the maps of the pieces of Lemma~\ref{lem:pieces} and the coefficient comparison behind~\eqref{eq:identity}. All LHS coefficients of a piece are $1$, so a map is a contraction on the full cube when flipping one bit changes the counts by at most $1$ in total~\cite{Bao:2015bfa,Hippelainen:2026paper2}. We write the maps in the presentation~\eqref{eq:s4-pieces}, in which the pin of $h\in\V$ gives a term its coefficient if $h$ lies in it and $0$ otherwise. Remark~\ref{rem:frames} transfers them to every other presentation.

\emph{The map of $\Tp W$, $|W|=n\ge3$.} A word is a set $X$ of pairs inside $W$, the pairs with bit $1$, viewed as the edge set of a graph on $W$ with degrees $\deg_X(w)$. The pin of $h\in W$ is the star of the $n-1$ pairs at $h$, and the pin of $h\notin W$ is $X=\emptyset$. The term $S(W)$ gets the count $1$ if $X\ne\emptyset$ and $0$ if $X=\emptyset$, and $S(w)$, of coefficient $n-2$, gets the count $\max(0,v_w(X))$ with $v_w(X)=2\deg_X(w)-1-|X|$. As $\deg_X(w)\le|X|$, this count is at most $\deg_X(w)-1\le n-2$. At the pin of $h\in W$ the counts are $1$ for $S(W)$, $2(n-1)-1-(n-1)=n-2$ for $S(h)$ and $\max(0,2-n)=0$ for the other $S(w)$, and at $X=\emptyset$ all counts vanish, which are the pins. Two facts give the contraction condition: (a) at every $X$ at most one $S(w)$ has a positive count, since two would need $2\deg_X(w),2\deg_X(w')\ge|X|+2$ while $\deg_X(w)+\deg_X(w')\le|X|+1$; (b) all $v_w(X)$ have the parity of $|X|+1$. Every cube edge adds one pair $e$ to some $X$. If $X=\emptyset$, the count of $S(W)$ goes from $0$ to $1$ and all $v_w$ are at most $0$ after the step. If $X\ne\emptyset$, the count of $S(W)$ stays $1$, and $v_w$ changes by $+1$ at the ends of $e$ and by $-1$ elsewhere, so every count changes by at most $1$. By (a) at most two counts change, and if two did, they could neither both rise nor both fall, so one would go from $1$ to $0$ and the other from $0$ to $1$, which means $v_w=1$ and $v_{w'}=0$ before the step, against (b).

\emph{The map of $\Up i$.} A word is a set $X\subseteq\V\setminus i$, the elements $j$ for which the pair $ij$ has bit $1$. The pin of $j\ne i$ is $\{j\}$ and the pin of $i$ is $\V\setminus i$, of size $N$. For $|X|=1$, $X=\{j\}$, the term $S(j)$ gets the count $1$; for $|X|\ge2$ the term $S(i)$, of coefficient $N-2$, gets $|X|-2$; all other counts are $0$. These are the pins, and adding an element to $X$ changes the counts by $1$ in total: from $|X|=0$ to $1$ one count of a single $S(j)$ appears, from $1$ to $2$ it disappears while $S(i)$ stays at $0$, and for $|X|\ge2$ the count of $S(i)$ grows by $1$.

\emph{The identity~\eqref{eq:identity}.} Let $c\in\prod_b[0,\beta_b]$, $\sum_bc_b=s$, $\sigma_i=r_i-c(i)$, and compare coefficients of subsets of $\V$ modulo complement. As $N+1\ge6$, pairs, single elements and the sets $\parties\setminus E_b$, which have at least three elements on either side, are three disjoint kinds, and the sets $\parties\setminus E_b$ are distinct. A pair $ij\subseteq\parties$ occurs in $\Tp{\parties\setminus E_b}$ for $i,j\notin E_b$, in $\Tp{E_b\cup\pur}$ for $i,j\in E_b$, and in $\Up i$ and $\Up j$. With $\sum_{b\colon i,j\notin E_b}c_b=s-c(i)-c(j)+\sum_{b\colon i,j\in E_b}c_b$ its weight is
\begin{equation*}
\sum_{b\colon i,j\notin E_b}(\beta_b-c_b)+\sum_{b\colon i,j\in E_b}c_b+\sigma_i+\sigma_j=\beta_{\overline\imath\overline\jmath}-s+c(i)+c(j)+\sigma_i+\sigma_j=a_{ij}\ .
\end{equation*}
The pair $i\pur$ occurs in $\Tp{E_b\cup\pur}$ for $i\in E_b$ and in $\Up i$, with weight $c(i)+\sigma_i=r_i$. The set $\parties\setminus E_b$ is the RHS term $W$ of $\Tp{\parties\setminus E_b}$, and its complement that of $\Tp{E_b\cup\pur}$, so its coefficient is $-(\beta_b-c_b)-c_b=-\beta_b$. For the single elements note that in $\Tp W$ the pairs at $w$ have total coefficient $|W|-1$ and $S(w)$ the coefficient $-(|W|-2)$, which add up to $1$ for $w\in W$ and $0$ for $w\notin W$, and that in $\Up i$ the same sum is $N-(N-2)=2$ at $i$ and $1-1=0$ at $j\ne i$. So the coefficient of $S(h)$ on the right of~\eqref{eq:identity} is the total coefficient of the pairs at $h$ minus the total weight of the pieces $\Tp W$ with $h\in W$ minus twice the weight of $\Up h$. For $h=i\in\parties$ the pairs at $i$ have total coefficient $r_i+\sum_{j\in\parties\setminus i}a_{ij}$, and the pieces $\Tp W$ containing $i$ have total weight $\sum_{b\colon i\notin E_b}(\beta_b-c_b)+\sum_{b\colon i\in E_b}c_b=\beta_{\overline\imath}-s+2c(i)$, so $S(i)$ has the coefficient
\begin{equation*}
r_i+\sum_{j\in\parties\setminus i}a_{ij}-\big(\beta_{\overline\imath}-s+2c(i)+2\sigma_i\big)=r_i+\sum_{j\in\parties\setminus i}a_{ij}-\rho_i=\mu_i
\end{equation*}
on the RHS. For $h=\pur$ the pairs at $\pur$ have total coefficient $\sum_ir_i$, the pieces $\Tp{E_b\cup\pur}$ total weight $s$, and there is no $\Up\pur$, so $S(\pur)=S(\parties)$ has the RHS coefficient $\sum_ir_i-s=\mu_\pur$. This proves~\eqref{eq:identity}.

\section{Addition of maps, and irreducibility certificates}\label{app:irred}

\subsection{Addition of maps with cancellation}\label{app:irred-addition}

Let $Q$ have integer coefficients. Its \emph{split cubes} are $\cube{|\alpha|}$ and $\cube{|\beta|}$, with $|\alpha|=\sum_l\alpha_l$ and $|\beta|=\sum_r\beta_r$, with one bit for each unit copy of an LHS term and of an RHS term, and the \emph{split occurrence word} of $a\in V$ has the bit $[a\in I]$ at every copy of a term $I$. A \emph{split map} of $Q$ is a map $f\colon\cube{|\alpha|}\to\cube{|\beta|}$ that sends the split occurrence word of every $a\in V$ to that of $a$ and does not increase Hamming distances. An instance $\MMI(X{:}Y{:}Z)$ has a split map. All its coefficients are $1$, and it is the piece $\Tp W$ of Lemma~\ref{lem:pieces} for the system of four vertices $X$, $Y$, $Z$ and $V\setminus(X\cup Y\cup Z)$, with $W$ the first three, in which all parties of one part have the occurrence words of that vertex. So the integer map of $\Tp W$ at $k=1$ is a split map of the instance.

\begin{lemma}[Addition with cancellation]\label{lem:addition}
If $Q_1$ and $Q_2$ have integer coefficients and split maps, then $Q_1+Q_2$, the sum of the coefficient vectors, has a split map. If $kQ$ has a split map, then $k\in\spec(Q)$. Consequently, if $kQ$ is a sum, with nonnegative integer coefficients, of inequalities that have split maps, then $k\in\spec(Q)$.
\end{lemma}

\begin{proof}
The inequality obtained by listing the copies of the terms of $Q_1$ and of $Q_2$ side by side, where a term may now occur on both sides, has the split map $(x^1,x^2)\mapsto(f_1(x^1),f_2(x^2))$, a construction given in~\cite{Grimaldi:2026lbq}: occurrence words go to occurrence words and Hamming distances add. The sum $Q_1+Q_2$ arises from this list by canceling, one pair at a time, an LHS copy and an RHS copy of the same term, so it suffices to show that one such cancellation preserves the existence of a split map.

Write the map before the cancellation as $F(x,t)=(G(x,t),h(x,t))$, where $t$ is the bit of the LHS copy, $h$ the bit of the RHS copy and $x$, $G$ the other bits. At the occurrence word $(x^{(a)},t_a)$ of $a\in V$ one has $h=t_a$, because the two copies belong to the same term, and the contraction condition reads
\begin{equation}\label{eq:sB-star}
|G(x,t)-G(x',t')|+|h(x,t)-h(x',t')|\le|x-x'|+|t-t'|\ ,
\end{equation}
with Hamming distances on the left. Call $t$ a fixed point at $x$ if $h(x,t)=t$. If $x=x^{(a)}$ for some $a\in V$, put $\tau(x)=t_a$. Otherwise let $\tau(x)$ be a fixed point at $x$ if there is one, and $0$ if there is none. Let $g(x)=G(x,\tau(x))$. If $x^{(a)}=x^{(b)}$ with $t_a\ne t_b$, then~\eqref{eq:sB-star} at the two occurrence words forces $G(x^{(a)},t_a)=G(x^{(b)},t_b)$, so the choice in $\tau$ does not affect $g$. At an occurrence word, $t_a$ is a fixed point and $g(x^{(a)})=G(x^{(a)},t_a)$ is the occurrence word of $a$ after the cancellation. For the contraction condition between $x$ and $x'$, suppose first that $\tau(x)$ and $\tau(x')$ are fixed points. Then~\eqref{eq:sB-star} at $(x,\tau(x))$ and $(x',\tau(x'))$ gives $|g(x)-g(x')|+|\tau(x)-\tau(x')|\le|x-x'|+|\tau(x)-\tau(x')|$. If $x$ has no fixed point, then $h(x,0)=1$ and $h(x,1)=0$, so~\eqref{eq:sB-star} at $(x,0)$ and $(x,1)$ gives $G(x,0)=G(x,1)$. Hence $g(x)=G(x,\tau(x'))$, and~\eqref{eq:sB-star} at $(x,\tau(x'))$ and $(x',\tau(x'))$ gives $|g(x)-g(x')|\le|x-x'|$. The case in which $x'$ has no fixed point is the same.

For the second statement, restrict a split map of $kQ$ to the words in which all $k\alpha_l$ copies of every LHS term $I_l$ carry the same bit. These words form a copy of $\cube L$ on which the Hamming distance is $k\dal$, and they contain the occurrence words. Let $n_r(u)$ be the number of copies of $J_r$ that carry the bit $1$ in the image of $u$. Then $n_r\in\{0,\dots,k\beta_r\}$, the occurrence word of $a$ goes to $k\beta_r[a\in J_r]$, and $\sum_r|n_r(u)-n_r(v)|$ is at most the Hamming distance of the images, hence at most $k\dal(u,v)$. So $n$ is an integer map of $kQ$ on the full cube. The last statement follows by induction on the number of summands.
\end{proof}

\subsection{Certificates of irreducibility}\label{app:irred-cert}

Entropy vectors of graph models with positive integer weights are integer vectors. For a graph model $g$ write $Q\cdot g=Q\cdot S(g)$.

\begin{lemma}[Certificate]\label{lem:cert}
Let $Q\in\Mon N$. Suppose given the following data.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Graph models $g$ with $Q\cdot g=0$, and the lattice $\Lambda=\{X\in\Z^{2^N-1}\colon X\cdot g=0\text{ for all these }g\}$.
\item Rows $\varphi_i(X)=X\cdot S(g_i)/h_i$, $i$ in a finite index set, for graph models $g_i$ and positive integers $h_i$ that divide all entries of $S(g_i)$, and their values $v_i=\varphi_i(Q)$.
\item A row $i_0$ with $v_{i_0}=1$.
\item A chain $i_1,\dots,i_t$ of rows with the following property for each $j=1,\dots,t$. Let $\Lambda_j$ be the subspace of $\Lambda\otimes\Q$ on which $\varphi_{i_0},\dots,\varphi_{i_{j-1}}$ vanish, put $u_i=0$ if $\varphi_i$ vanishes on $\Lambda_j$ and $u_i=v_i$ otherwise, and put $l_i=0$ for $i\ne i_j$ and $l_{i_j}=1$. There are integers $w_i$, almost all $0$, with $\sum_iw_i\varphi_i=0$ on $\Lambda$ and $\sum_i\max(w_il_i,w_iu_i)<0$.
\item The rows $\varphi_{i_0},\dots,\varphi_{i_t}$ vanish together only at $0$ on $\Lambda\otimes\Q$.
\end{enumerate}
Then $Q$ is irreducible.
\end{lemma}

\begin{proof}
Let $Q=Q_1+Q_2$ with $Q_1,Q_2\in\Mon N$. At every graph model of (i) the numbers $Q_1\cdot g$ and $Q_2\cdot g$ are nonnegative with sum $0$, so $Q_1,Q_2\in\Lambda$. For every row, $\varphi_i(Q_1)$ and $\varphi_i(Q_2)$ are nonnegative integers with sum $v_i$. By (iii) one of them vanishes at $i_0$, and we call that summand $X$. Suppose that $\varphi_{i_0}(X)=\dots=\varphi_{i_{j-1}}(X)=0$. Then $X\in\Lambda_j$, so $0\le \varphi_i(X)\le u_i$ for every $i$. If $\varphi_{i_j}(X)\ge1$, then $l_i\le \varphi_i(X)\le u_i$ for all $i$, and
\begin{equation*}
0=\sum_iw_i\varphi_i(X)\le\sum_i\max(w_il_i,w_iu_i)<0\ ,
\end{equation*}
a contradiction. So $\varphi_{i_j}(X)=0$, and by induction all rows of the chain vanish at $X$. By (v), $X=0$.
\end{proof}

\section{Further examples}\label{app:examples}

\subsection{Two irreducible inequalities on seven parties}\label{app:printed}

The inequalities $\Ir3$ and $\Ir4$ of Proposition~\ref{prop:spectra} are
\begin{equation}\label{eq:R3}
\begin{split}
\Ir3:\quad&\big(AB+AC+AD+AE+AF+AG+BC+BD\\
&\quad+BE+BF+BG+CD+CE+CF+CG+DE\\
&\quad+DF+DG+EF+EG+FG\big)+ADG+BEG+CFG\\
&\quad+\big(ABCDEG+ABCDFG+ABCEFG\\
&\quad+ABDEFG+ACDEFG+BCDEFG\big)\\
&\qquad\ge\ 5\big(A+B+C+D+E+F+G\big)+ABEG+ACDG+ADFG\\
&\qquad\quad+BCFG+BDEG+CEFG+4ABCDEFG\ ,
\end{split}
\end{equation}
and, with $32$ LHS and $15$ RHS terms,
\begin{equation}\label{eq:R4}
\begin{split}
\Ir4:\quad&2\big(BG+DF\big)+\big(AB+AC+AD+AE+AF+AG+BC\\
&\quad+BD+BE+BF+CD+CE+CF+CG\\
&\quad+DE+DG+EF+EG+FG\big)+ABF+BCD+EFG+ABCEF\\
&\quad+\big(ABCDEF+ABCDEG+ABCDFG+ABCEFG\\
&\quad+ABDEFG+ACDEFG+BCDEFG\big)\\
&\qquad\ge\ 5\big(A+C+E\big)+6\big(B+D+F+G\big)+ABCE+ABCF+ABDF\\
&\qquad\quad+AEFG+BCDG+BEFG+CDEF+5ABCDEFG\ .
\end{split}
\end{equation}

\subsection{The construction for $\ell=5$}\label{sec:single-example}

Table~\ref{tab:single} shows the construction for $\ell=5$, where $w=(1,-2,1,-3,2,-1)$, $\|w\|_1=10$, $\xi(B)=3$, $p=3$, $N=16$ and $D=8$, with $j_0=6$. Of the eight blocks~\ref{it:s6-swaps} of Section~\ref{sec:single-blocks}, the two swaps at level $0$ have $\lambda_E=c_E=\frac45$, the link at level $0$, the block $\{6,e_{0,1},e_{0,2},e_{0,3},e_{2,1}\}$, has $\lambda_E=-\frac45$ and $c_E=\frac15$, and the other five have $\lambda_E=c_E=0$. So $s=4$, and the demands are $r=(0,1,1,1,1,3)$ on the columns, $1$ on the extras of level $0$, $3$ on $e_{1,1}$, $4$ on $e_{2,1}$, and $0$ elsewhere. With $w\cdot\mathbf1=-2$ and $w\cdot r=-5$,~\eqref{eq:s6-constant} gives $c'_0=\frac15$ at every point of $\Pcov(E,r)$. As $5c$ is integral, this cover inequality on $16$ parties has $\spec=\specA=\{5,10,15,\dots\}$. The bound $\xi(B)/2=\frac32$ is weak at this size and becomes strong only for large $\ell$.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{|l|l|l|l|r|r|}
\hline\hline
block & sign vector & columns & extras & $\lambda_E$ & $c_E$\\
\hline
$E_1$ & $u_1=(+,+,+,+,+,-)$ & $6$ & $e_{0,1},e_{1,1},e_{2,1}$ & $-3/5$ & $2/5$\\
$E_2$ & $u_2=(+,+,+,-,-,+)$ & $4,5$ & $e_{1,1},e_{2,1}$ & $-3/5$ & $2/5$\\
$E_3$ & $u_3=(+,+,-,-,-,-)$ & $3,4,5,6$ & $e_{2,1}$ & $2/5$ & $2/5$\\
$E_4$ & $u_4=(+,-,+,+,-,-)$ & $2,5,6$ & $e_{0,1},e_{2,1}$ & $1/5$ & $1/5$\\
$E_5$ & $u_5=(+,-,-,+,+,+)$ & $2,3$ & $e_{1,1},e_{2,1}$ & $-2/5$ & $3/5$\\
$E'$ & $-u_1$ & $1,2,3,4,5$ & $e_{0,1},e_{1,1}$ & $0$ & $0$\\
$E_0$ & $\varepsilon=(+,-,+,-,+,-)$ & $2,4,6$ & $e_{0,1},e_{2,1}$ & $1/5$ & $1/5$\\
\hline\hline
\end{tabular}
\caption{The blocks~(i) to~(iii) of the construction for the $5\times6$ matrix $B$ with rows $u_1,\dots,u_5$: the sign vector whose entries $-1$ give the columns of the block, its columns and extras, a solution $\lambda$ of~\eqref{eq:s6-span} with $j_0=6$, and the point $c$. The block $E_0$ has the coordinate $\frac15$ at every point of the cover polytope.}\label{tab:single}
\end{table}

\subsection{The largest denominators found}\label{sec:irreducible-table}

For small $N$ a computer search for cover data finds larger forced denominators than the construction of Theorem~\ref{thm:single}. Table~\ref{tab:dN} lists the largest value $d_N$ found. In each case the cover polytope is a single point with least common denominator $d_N$, so the cover inequality has the spectra $\{d_N,2d_N,3d_N,\dots\}$, and some coordinate has the denominator $d_N$, so by the proof of Theorem~\ref{thm:irred} it has an irreducible summand with $\specA\subseteq d_N\Z$. The bound of Proposition~\ref{prop:singlecap} is $16^8\approx4.3\cdot10^9$ at $N=16$. The data are in the code repository.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{|l|r|r|r|r|r|r|r|r|r|r|}
\hline\hline
$N$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$\\
\hline
$d_N$ & $4$ & $6$ & $19$ & $40$ & $126$ & $318$ & $861$ & $2300$ & $5836$ & $22285$\\
block size & $3$ & $3$ & $4$ & $4$ & $5$ & $5$ & $6$ & $6$ & $6$ & $7$\\
total $s$ & $4$ & $3$ & $5$ & $6$ & $5$ & $5$ & $5$ & $8$ & $7$ & $8$\\
\hline\hline
\end{tabular}
\caption{The largest forced denominator $d_N$ found by a search for cover data with $\beta=1$ and $\gamma=1$ on $N$ parties, with the size of the blocks and the total $s$ of the data that realize it. The number of blocks is $N$.}\label{tab:dN}
\end{table}

\subsection{Two sums}\label{sec:sums-instances}

The first sum adds the two examples of Section~\ref{sec:cover-examples} on the same six parties $A,\dots,F$. Let $C_2'$ be the cover inequality of the data of Example~\ref{ex:C2} with a seventh, private party $G$ of weight $\gamma_G=3$, on $P_1=\{A,\dots,G\}$, and $C_3'$ that of the data of Example~\ref{ex:C3} with its party $G$ renamed $H$ and given the weight $\gamma_H=4$, on $P_2=\{A,\dots,F,H\}$. The weights do not enter the inequalities, so $C_3'$ is $C_3$ with $G$ renamed $H$, while in $C_2'$ the party $G$ enters the pairs with $A,\dots,F$ and all terms with more than two parties. Here $D_1=2$ and $D_2=3$, the parties $A,\dots,F$ weigh $6$ in both data, and $\gamma(P_1\setminus P_2)=\gamma_G=3>2$ and $\gamma(P_2\setminus P_1)=\gamma_H=4>3$ give~\eqref{eq:s8-hyp}. With the weight $1$ that $G$ has in Example~\ref{ex:C3} the hypothesis would fail: a private party has to weigh more than a block. For $N=8$ the sum $C_2'+C_3'$ is
\begin{equation}\label{eq:sum8}
\begin{split}
&3\big(AB+AC+BC+DE+DF+EF+AD+BE+CF\big)\\
&\quad+2\big(AE+AF+BD+BF+CD+CE\big)\\
&\quad+2\big(AG+BG+CG+DG+EG+FG\big)\\
&\quad+2\big(AH+BH+CH+DH+EH+FH\big)\\
&\quad+\big(ABCDEG+ABCDFG+ABCEFG+ABDEFG+ACDEFG+BCDEFG\big)\\
&\quad+\big(ABCDEH+ABCDFH+ABCEFH+ABDEFH+ACDEFH+BCDEFH\big)\\
&\qquad\ge\ ABCDG+ABCEG+ABCFG+ADEFG+BDEFG+CDEFG\\
&\qquad\quad+3ABCDEFG+ABEH+ACDH+ADFH+BCFH+BDEH+CEFH\\
&\qquad\quad+4ABCDEFH+13\big(A+B+C+D+E+F\big)+9G+8H\ ,
\end{split}
\end{equation}
with $L=39$, $R=22$ and coefficients of greatest common divisor $1$. By Theorem~\ref{thm:overlap} it is valid and superbalanced, with
\begin{equation*}
\spec(C_2'+C_3')=\specA(C_2'+C_3')=\{2,4,6,\dots\}\cap\{3,6,9,\dots\}=\{6,12,18,\dots\}\ .
\end{equation*}
The word $\zhat_1$ has bit $1$ on the six LHS terms with six parties that contain $G$, and there every map for $k(C_2'+C_3')$ gives the six block terms of $C_2'$ the count $k/2$. At $\zhat_2$, with bit $1$ on the six terms that contain $H$, the block terms of $C_3'$ receive $k/3$. The factor $6$ is forced by the two words together.

The second sum $Q_{16}$, on $N=16$ parties, has ten summands, one for each two-element set of five private parties, each on these two and eleven shared parties, with eleven blocks of five shared parties, all bounds $1$, and a cover polytope that is a single point. The data were found by a computer search and are in the code repository. With weight $1$ on the shared and $6$ on the private parties, $D_a=5$, and since no two-element set contains another, $P_a\setminus P_{a'}$ contains a private party of weight $6>5$, so Theorem~\ref{thm:overlap} applies. The coefficients of $Q_{16}$ have greatest common divisor $1$, the ten points have the pairwise coprime denominators $71$, $73$, $79$, $83$, $85$, $89$, $91$, $93$, $101$ and $118$, and $\kmin(Q_{16})=\kminA(Q_{16})$ is their product, $25931225797363032510>16^{16}$. The points and their denominators are computed in exact rational arithmetic, and the rest is Theorem~\ref{thm:overlap}.

\section{The computations}\label{app:comp}

The proofs of Theorems~\ref{thm:main} and~\ref{thm:consequences} use no computation. The computations below concern the explicit inequalities and data of the paper. Every check is done in exact arithmetic, with integers and rational numbers and with integer and rational matrices. The programs are written in Python and use the libraries NumPy and python-flint. The cover data behind Table~\ref{tab:dN} and the sum $Q_{16}$, the stars of Table~\ref{tab:spectra}, the decompositions of $2\Ir2$, $3\Ir3$ and $4\Ir4$ into instances of $\MMI$, and the certificates for $\Ir2$, $\Ir3$ and $\Ir4$ were found by computer searches, and the programs check each of them directly against the definitions. The repository contains the programs and these data, and the programs print the cover data that the paper does not print.

\emph{Cover data (Examples~\ref{ex:C2} and~\ref{ex:C3}, Tables~\ref{tab:single},~\ref{tab:dN} and~\ref{tab:list11}).} For each set of cover data the program checks~\eqref{eq:H1}--\eqref{eq:H4}, computes $\Cov Er$ from~\eqref{eq:s4-coeff}, and checks superbalance and, except for Table~\ref{tab:single}, the identity~\eqref{eq:identity}. The inequalities $C_2$ and $C_3$ are compared with~\eqref{eq:C2} and~\eqref{eq:C3} as printed, and their one-point polytope at $\zhat$ with~\eqref{eq:s4-onepoint}. For Table~\ref{tab:single} the program computes the kernel vector, the blocks, the numbers $\lambda_E$ and the point $c$ from the matrix $B$ and finds $c_0=\frac15$. For Tables~\ref{tab:dN} and~\ref{tab:list11} it checks that $c$ is the unique solution of the equations of the cover polytope and that its coordinates have the stated denominators.

\emph{The spectra of $\Ir2$, $\Ir3$ and $\Ir4$ (Proposition~\ref{prop:spectra}, Table~\ref{tab:spectra}).} For the lower side the program checks that all Bell values vanish, that the inequality is tight at the star of the table with no tied LHS term, and that the one-point polytope at the star word is a single point whose coin counts are the point $c$ of the table. For the upper side it checks that $\Ir d$ is a sum of instances of $\MMI$ with positive rational weights, $d$ times each of which is an integer. The sums have $20$, $35$ and $38$ distinct instances, and $20$, $45$ and $68$ instances counted with multiplicity after multiplication by $d$. The program also checks $C_2=\Ir2+\MMI(A{:}B{:}C)+\MMI(D{:}E{:}F)$ and $\Ir3=C_3-\MMI(A{:}D{:}G)-\MMI(B{:}E{:}G)-\MMI(C{:}F{:}G)$.

\emph{The irreducibility of $\Ir2$, $\Ir3$ and $\Ir4$ (Proposition~\ref{prop:spectra}, Lemma~\ref{lem:cert}).} The certificates of Lemma~\ref{lem:cert} have chains of $31$, $53$ and $61$ rows on lattices $\Lambda$ of rank $32$, $54$ and $62$. The programs compare the inequality of each certificate with the printed one, recompute the entropy vectors by enumerating the cuts, and check every item of the lemma.

\emph{The sums $C_2'+C_3'$ and $Q_{16}$ (Appendix~\ref{sec:sums-instances}).} The program checks the cover data of every summand and~\eqref{eq:s8-hyp} for every pair of summands, forms the sum, checks that no term lies on both sides and that the coefficients have greatest common divisor $1$, and for $N=8$ compares the sum with~\eqref{eq:sum8} as printed. At each word $\zhat_a$ it checks that the one-point polytope of the sum is a single point whose coordinates at the block terms of $C_a$ are those of the point of $\Pcov_a$. For $Q_{16}$ the least common multiple of the ten denominators is $25931225797363032510$, which exceeds $16^{16}=18446744073709551616$. These are the lower sides of the two spectra. The upper sides are given by Theorem~\ref{thm:overlap}, and no map is computed.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Ryu:2006bv}
S.~Ryu and T.~Takayanagi, {Holographic Derivation of Entanglement Entropy from
  the anti--de Sitter Space/Conformal Field Theory Correspondence}, Phys. Rev.
  Lett. 96 (2006), 181602, \url{https://doi.org/10.1103/PhysRevLett.96.181602};
  arXiv:\href{https://arxiv.org/abs/hep-th/0603001}{hep-th/0603001}.

\bibitem{Ryu:2006ef}
S.~Ryu and T.~Takayanagi, {Aspects of Holographic Entanglement Entropy}, JHEP
  08 (2006), 045, \url{https://doi.org/10.1088/1126-6708/2006/08/045};
  arXiv:\href{https://arxiv.org/abs/hep-th/0605073}{hep-th/0605073}.

\bibitem{Headrick:2007km}
M.~Headrick and T.~Takayanagi, {A Holographic proof of the strong subadditivity
  of entanglement entropy}, Phys. Rev. D 76 (2007), 106013,
  \url{https://doi.org/10.1103/PhysRevD.76.106013};
  arXiv:\href{https://arxiv.org/abs/0704.3719}{0704.3719}.

\bibitem{Hayden:2011ag}
P.~Hayden, M.~Headrick, and A.~Maloney, {Holographic Mutual Information is
  Monogamous}, Phys. Rev. D 87 (2013), no.~4, 046003,
  \url{https://doi.org/10.1103/PhysRevD.87.046003};
  arXiv:\href{https://arxiv.org/abs/1107.2940}{1107.2940}.

\bibitem{Bao:2015bfa}
N.~Bao, S.~Nezami, H.~Ooguri, B.~Stoica, J.~Sully, and M.~Walter, {The
  Holographic Entropy Cone}, JHEP 09 (2015), 130,
  \url{https://doi.org/10.1007/JHEP09(2015)130};
  arXiv:\href{https://arxiv.org/abs/1505.07839}{1505.07839}.

\bibitem{HernandezCuenca:2019wgh}
S.~Hern{\'a}ndez~Cuenca, {Holographic entropy cone for five regions}, Phys.
  Rev. D 100 (2019), no.~2, 026004,
  \url{https://doi.org/10.1103/PhysRevD.100.026004};
  arXiv:\href{https://arxiv.org/abs/1903.09148}{1903.09148}.

\bibitem{Czech:2023xed}
B.~Czech, S.~Shuai, Y.~Wang, and D.~Zhang, {Holographic entropy inequalities
  and the topology of entanglement wedge nesting}, Phys. Rev. D 109 (2024),
  no.~10, L101903, \url{https://doi.org/10.1103/PhysRevD.109.L101903};
  arXiv:\href{https://arxiv.org/abs/2309.15145}{2309.15145}.

\bibitem{Czech:2024rco}
B.~Czech, Y.~Liu, and B.~Yu, {Two infinite families of facets of the
  holographic entropy cone}, SciPost Phys. 17 (2024), 084,
  \url{https://doi.org/10.21468/SciPostPhys.17.3.084};
  arXiv:\href{https://arxiv.org/abs/2401.13029}{2401.13029}.

\bibitem{Dayawansa_2026}
K.~Dayawansa, {An infinite family of superbalanced facets of the holographic
  entropy cone for every $N\ge6$}, preprint (2026),
  \url{https://hexagonmath.org/2612.01909v1}.

\bibitem{Petkov_2026}
S.~Petkov, {Two ladder families of facets of the holographic entropy cone},
  preprint (2026), \url{https://hexagonmath.org/2612.05294v1}.

\bibitem{Akers:2021lms}
C.~Akers, S.~Hern{\'a}ndez-Cuenca, and P.~Rath, {Quantum Extremal Surfaces and
  the Holographic Entropy Cone}, JHEP 11 (2021), 177,
  \url{https://doi.org/10.1007/JHEP11(2021)177};
  arXiv:\href{https://arxiv.org/abs/2108.07280}{2108.07280}.

\bibitem{Avis:2021xnz}
D.~Avis and S.~Hern{\'a}ndez-Cuenca, {On the foundations and extremal structure
  of the holographic entropy cone}, Discrete Appl. Math. 328 (2023), 16--39,
  \url{https://doi.org/10.1016/j.dam.2022.11.016};
  arXiv:\href{https://arxiv.org/abs/2102.07535}{2102.07535}.

\bibitem{Li:2022jji}
N.~Li, C.-S. Dong, D.-H. Du, and F.-W. Shu, {Improved proof-by-contraction
  method and relative homologous entropy inequalities}, JHEP 06 (2022), 153,
  \url{https://doi.org/10.1007/JHEP06(2022)153};
  arXiv:\href{https://arxiv.org/abs/2204.03192}{2204.03192}.

\bibitem{Bao:2024obe}
N.~Bao and J.~Naskar, {Properties of the contraction map for holographic
  entanglement entropy inequalities}, JHEP 06 (2024), 039,
  \url{https://doi.org/10.1007/JHEP06(2024)039};
  arXiv:\href{https://arxiv.org/abs/2403.13283}{2403.13283}.

\bibitem{Bao:2024azn}
N.~Bao, K.~Furuya, and J.~Naskar, {Towards a complete classification of
  holographic entropy inequalities}, JHEP 03 (2025), 117,
  \url{https://doi.org/10.1007/JHEP03(2025)117};
  arXiv:\href{https://arxiv.org/abs/2409.17317}{2409.17317}.

\bibitem{Czech:2025tds}
B.~Czech and S.~Shuai, {Nesting is not contracting}, JHEP 06 (2025), 122,
  \url{https://doi.org/10.1007/JHEP06(2025)122};
  arXiv:\href{https://arxiv.org/abs/2501.17222}{2501.17222}.

\bibitem{Grimaldi:2026lbq}
G.~Grimaldi, M.~Headrick, V.~E. Hubeny, and P.~Shteyner, {Combinatorial
  properties of holographic entropy inequalities}, preprint (2026),
  arXiv:\href{https://arxiv.org/abs/2601.09987}{2601.09987}.

\bibitem{Czech:2026zca}
B.~Czech, Y.~Feng, X.~Wu, and M.~Xie, {Holographic entropy inequalities pass
  the majorization test}, SciPost Phys. 21 (2026), no.~2, 048,
  \url{https://doi.org/10.21468/SciPostPhys.21.2.048};
  arXiv:\href{https://arxiv.org/abs/2601.09989}{2601.09989}.

\bibitem{Czech:2026tgj}
B.~Czech and S.~Shuai, {Renormalization group is the principle behind the
  holographic entropy cone}, JHEP 07 (2026), 165,
  \url{https://doi.org/10.1007/JHEP07(2026)165};
  arXiv:\href{https://arxiv.org/abs/2601.02472}{2601.02472}.

\bibitem{Bao:2025sjn}
N.~Bao, K.~Furuya, and J.~Naskar, {On the completeness of contraction map proof
  method for holographic entropy inequalities}, JHEP 12 (2025), 140,
  \url{https://doi.org/10.1007/JHEP12(2025)140};
  arXiv:\href{https://arxiv.org/abs/2506.18086v3}{2506.18086v3}.

\bibitem{Hubeny:2018ijt}
V.~E. Hubeny, M.~Rangamani, and M.~Rota, {The holographic entropy arrangement},
  Fortsch. Phys. 67 (2019), no.~4, 1900011,
  \url{https://doi.org/10.1002/prop.201900011};
  arXiv:\href{https://arxiv.org/abs/1812.08133}{1812.08133}.

\bibitem{He:2020xuo}
T.~He, V.~E. Hubeny, and M.~Rangamani, {Superbalance of Holographic Entropy
  Inequalities}, JHEP 07 (2020), 245,
  \url{https://doi.org/10.1007/JHEP07(2020)245};
  arXiv:\href{https://arxiv.org/abs/2002.04558}{2002.04558}.

\bibitem{Hippelainen:2026paper1}
A.~Hippel{\"a}inen, {Holographic entropy inequalities without unscaled
  contraction proofs}, preprint (2026),
  \url{https://hexagonmath.org/2611.00252v1}.

\bibitem{Grimaldi:2026sxp}
G.~Grimaldi, M.~Headrick, V.~E. Hubeny, and P.~Shteyner, {Real contraction maps
  and holographic entropy inequalities}, preprint (2026),
  arXiv:\href{https://arxiv.org/abs/2612.19239}{2612.19239}.

\bibitem{Hippelainen:2026paper2}
A.~Hippel{\"a}inen, {Balanced and superbalanced holographic entropy
  inequalities with arbitrarily large contraction scaling}, preprint (2026),
  \url{https://hexagonmath.org/2611.00946v1}.

\bibitem{Alon_1997}
N.~Alon and V.~H. V{\~u}, {Anti-Hadamard Matrices, Coin Weighing, Threshold
  Gates, and Indecomposable Hypergraphs}, J. Combin. Theory Ser. A 79 (1997),
  no.~1, 133--160, \url{https://doi.org/10.1006/jcta.1997.2780}.

\bibitem{Furedi_1992}
Z.~F{\"u}redi, {Indecomposable regular graphs and hypergraphs}, Discrete Math.
  101 (1992), no.~1-3, 59--64,
  \url{https://doi.org/10.1016/0012-365X(92)90590-C}.

\bibitem{Madiman_2010}
M.~Madiman and P.~Tetali, {Information Inequalities for Joint Distributions,
  With Interpretations and Applications}, IEEE Trans. Inform. Theory 56 (2010),
  no.~6, 2699--2713, \url{https://doi.org/10.1109/TIT.2010.2046253};
  arXiv:\href{https://arxiv.org/abs/0901.0044}{0901.0044}.

\bibitem{Balister_2012}
P.~Balister and B.~Bollob{\'a}s, {Projections, entropy and sumsets},
  Combinatorica 32 (2012), no.~2, 125--141,
  \url{https://doi.org/10.1007/s00493-012-2453-1};
  arXiv:\href{https://arxiv.org/abs/0711.1151}{0711.1151}.

\bibitem{Qu_2026}
Y.~Qu and J.~Lee, {Arithmetic Universality and Integer Decomposition in
  Disjunctions of Three Staircase Simplices}, preprint (2026),
  arXiv:\href{https://arxiv.org/abs/2611.21345}{2611.21345}.

\bibitem{Ligthart_2026}
K.~Ligthart, {Value Functions of Separable Convex Integer Programs are
  Periodically Convex}, preprint (2026),
  arXiv:\href{https://arxiv.org/abs/2606.30330}{2606.30330}.

\bibitem{Martin_2026}
T.~Martin, {Emergence: Lean 4 formalization of integer contraction maps for
  holographic entropy inequalities}, Lean library, December 2026,
  \url{https://github.com/silentonroot/Emergence}.

\bibitem{Zenodo_24752793}
{Anonymous}, {Extending contraction proofs of holographic entropy
  inequalities}, preprint (2026),
  \url{https://doi.org/10.5281/zenodo.24752793}.

\bibitem{Thirumal_2026}
S.~Thirumal, {A holographic facet without an unscaled integer contraction},
  preprint (2026), \url{https://hexagonmath.org/2612.04363v1}.

\bibitem{Sion_1958}
M.~Sion, {On general minimax theorems}, Pacific J. Math. 8 (1958), no.~1,
  171--176, \url{https://doi.org/10.2140/pjm.1958.8.171}.

\bibitem{Montgomery_2006}
H.~L. Montgomery and R.~C. Vaughan, {Multiplicative Number Theory {I}:
  Classical Theory}, Cambridge University Press, 2006,
  \url{https://doi.org/10.1017/CBO9780511618314}.

\bibitem{Gonzalez_1985}
T.~F. Gonzalez, {Clustering to minimize the maximum intercluster distance},
  Theoret. Comput. Sci. 38 (1985), 293--306,
  \url{https://doi.org/10.1016/0304-3975(85)90224-5}.

\bibitem{Czech:2022fzb}
B.~Czech and Y.~Wang, {A holographic inequality for N = 7 regions}, JHEP 01
  (2023), 101, \url{https://doi.org/10.1007/JHEP01(2023)101};
  arXiv:\href{https://arxiv.org/abs/2209.10547}{2209.10547}.

\bibitem{Ganz_2026}
D.~Ganz, {Four prescribed values of a nonexpansive map}, preprint (2026),
  \url{https://hexagonmath.org/2612.08167v1}.

\bibitem{Lin_2026}
D.~Lin, {Minimum-cut bridges and unavoidable cycles in holographic graph
  entropies}, preprint (2026), \url{https://hexagonmath.org/2612.00419v1},
  \url{https://doi.org/10.5281/zenodo.24435200}.

\bibitem{Bruns_2010}
W.~Bruns and B.~Ichim, {Normaliz: Algorithms for affine monoids and rational
  cones}, J. Algebra 324 (2010), no.~5, 1098--1113,
  \url{https://doi.org/10.1016/j.jalgebra.2010.01.031};
  arXiv:\href{https://arxiv.org/abs/0910.2845}{0910.2845}.

\bibitem{Hemmecke_2008}
R.~Hemmecke, J.~Morton, A.~Shiu, B.~Sturmfels, and O.~Wienand, {Three
  Counter-Examples on Semi-Graphoids}, Combin. Probab. Comput. 17 (2008),
  no.~2, 239--257, \url{https://doi.org/10.1017/S0963548307008838};
  arXiv:\href{https://arxiv.org/abs/math/0610451}{math/0610451}.

\end{thebibliography}
\end{document}